\documentclass[a4paper,11pt]{amsart}
\usepackage{geometry}
\usepackage[breaklinks,colorlinks]{hyperref}
\usepackage{amsthm,amssymb,amsmath,hyperref,array}
\hypersetup{citecolor=red,linkcolor=blue,urlcolor=blue}
\usepackage{mathrsfs}
\usepackage{mdframed}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage{graphicx,enumerate}
\usepackage{mathtools,bm}
\usepackage{enumitem,booktabs}
\usepackage{needspace,titlesec,mathscinet,cite}
\usepackage[nosort]{cleveref}
\Crefname{subsection}{Subsection}{Subsections}

\titleformat{\section}[block]
{\normalfont\scshape\centering}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}
{.7\linespacing plus \linespacing}{.5\linespacing}
\titleformat{\subsection}[hang]
{\normalfont\bfseries\boldmath}{\thesubsection.}{.5em}{}
\titlespacing*{\subsection}{0pt}
{3.25ex plus 1ex minus .2ex}{1.5ex plus .2ex}
\titleformat{\subsubsection}[runin]
{\normalfont\bfseries\boldmath}{\thesubsubsection.}{.5em}{}
\titlespacing*{\subsubsection}{0pt}
{.5\linespacing plus .7\linespacing}{.5em}
\titleformat{\paragraph}[runin]
{\normalfont\normalsize\bfseries}{\theparagraph.}{.5em}{}
\titlespacing*{\paragraph}{0pt}
{3.25ex plus 1ex minus .2ex}{1em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{definition}

\theoremstyle{plain}
\numberwithin{equation}{section}

\allowdisplaybreaks
\begin{document}
	\title[]{Strictly Singular Composition Operators on Hardy--Orlicz Spaces}
	
	\author{Xiuzhang Chen$^\dagger$   }
	
	\address{Xiuzhang Chen, Department of Mathematics, Shantou University, Shantou, 515063, Guangdong, P.R. China. }
	\email{xzchen2019@163.com}
	
	\begin{abstract}
		Let $\psi$ be an Orlicz function and let $\varphi$ be an analytic self-map of the unit disk. We study strict singularity of composition operators $C_\varphi$ on Hardy--Orlicz spaces $H^\psi$. We prove that $C_\varphi$ is strictly singular on $H^\psi$ if and only if it is compact on the classical Hardy space $H^2$ and weakly compact on $H^\psi$. We characterize those Orlicz functions $\psi$ for which every strictly singular composition operator on $H^\psi$ is compact. We give separate criteria for strict singularity according to whether $\psi$ satisfies the $\Delta_2$-condition. Let $\rho_\varphi$ be the Carleson function of the pullback measure induced by $\varphi$. If $\psi$ satisfies the $\Delta_2$-condition, then the following statements are equivalent: $C_\varphi$ is strictly singular on $H^\psi$; $C_\varphi$ is compact on $H^\psi$; $\lim_{h\to0}{\rho_\varphi(h)}/h=0$. Otherwise, the following statements are equivalent: $C_\varphi$ is strictly singular on $H^\psi$; $C_\varphi$ is weakly compact on $H^\psi$; $\liminf_{h\to0}h\psi\left(\varepsilon\psi^{-1}(1/\rho_\varphi(h))\right)>0$ for every $\varepsilon>0$. This work is inspired by Laitila, Nieminen, Saksman and Tylli's characterization of strictly singular composition operators on the Hardy space $H^p$ and Lef\`evre, Li, Queff\'elec and Rodr\'iguez-Piazza's study on composition operators on Hardy--Orlicz spaces.

	\end{abstract}
	
	\thanks{$\dagger$ Corresponding author.}
	\maketitle
	
	\section{Introduction}\label{sec:introduction}
	
	Let \(\mathbb{N}\) be the set of all positive integers.
	Let ${\mathbb{D}}=\{z\in{\mathbb{C}}:|z|<1\}$ and ${\mathbb{T}}=\{z\in{\mathbb{C}}:|z|=1\}$, and let $m$
	denote normalized arc measure on ${\mathbb{T}}$.
	An Orlicz function is a nondecreasing convex function
	$\psi\colon[0,\infty)\to[0,\infty)$ such that $\psi(0)=0$ and
	$\psi(t) \to \infty$ as \(t \to \infty\).
	For a measurable
	function $g$ on ${\mathbb{T}}$, its Luxemburg norm is
	\[
	\|g\|_\psi=\inf\left\{\lambda>0:
	\int_{\mathbb{T}}\psi(|g|/\lambda) dm\leq1\right\}.
	\]
	When \(\psi(t)=t^p\), \(1 \leq p < \infty\), the Luxemburg norm is the \(L^p\)-norm.
	The Orlicz space $L^\psi(m)$ consists of measurable
	functions $g$ with \(\|g\|_\psi < \infty\), and it is a Banach space with the Luxemburg norm. The  Morse--Transue space is
	\[
	M^\psi(m)=\left\{g\in L^\psi(m):
	\int_{\mathbb{T}}\psi(|g|/\lambda) dm<\infty\text{ for every }\lambda>0\right\},
	\]
	and it is the closure of $L^\infty$ in $L^\psi(m)$. 
	For the theory of the Orlicz spaces, see 
	\cite{MR1113700,MR3931352}.
	
	The Hardy--Orlicz space $H^\psi$ consists of the analytic functions
	$f$ on ${\mathbb{D}}$ for which
	\[
	\|f\|_{H^\psi}:=\sup_{0\leq r<1}\|f_r\|_\psi<\infty,
	\]
	where $f_r(e^{i\theta}):=f(re^{i\theta})$.
	We write $\|f\|_\psi=\|f\|_{H^\psi}$.
	If \(\psi(t)=t^p\), \(1 \leq p < \infty\), we get the Hardy space \(H^p\), which is the space of analytic functions \(f\colon \mathbb{D} \to \mathbb{C}\) such that
	\[
	\|f\|_{H^p}:=\sup_{0\le r<1}\|f_r\|_p < \infty.
	\]
	When \(f\in H^p\), the Fatou--Riesz Theorem asserts that the boundary limits \(f^*(\zeta)=\lim_{r\to 1^-}f_r(\zeta)\) exist a.e. on \(\mathbb{T}\) and \(\|f\|_{H^p}=\|f^*\|_{L^p}\).
	For more results about the Hardy spaces, we refer to \cite{MR268655,MR2261424}.
	Note that $H^\psi = \{ f \in H^1 : f^* \in L^\psi(m) \}$ and $\|f\|_\psi = \|f^*\|_\psi$, see \cite[Proposition 3.1]{MR2681410}.
	The Hardy--Morse--Transue space $HM^\psi$ consists of the functions $f \in H^\psi$ with $f^* \in M^\psi(m)$, and it is the closure of $H^\infty$ in $H^\psi$, where $H^\infty$ is the space of all bounded analytic functions on $\mathbb D$. We refer the reader to \cite{MR2681410,MR5071188} for further details.
	
	Let $H(\mathbb D)$ be the space of all analytic functions on $\mathbb D$.
	For each analytic self-map $\varphi:{\mathbb{D}}\to{\mathbb{D}}$,
	the composition operator \(C_\varphi\) is defined by
	\[C_\varphi(f) = f \circ \varphi,\qquad f\in H(\mathbb{D}).\]
	It is well-known that \(C_\varphi\) is bounded on the Hardy space \(H^p\) for each analytic self-map $\varphi$ of
	\(\mathbb{D}\) by the Littlewood subordination principle \cite[Theorem 1.7]{MR268655}.
	Composition operators are widely studied on analytic function spaces; comprehensive surveys can be found in \cite{MR1397026, MR1237406, MR5071188}.
	Shapiro \cite{MR0881273} proved that $C_\varphi:H^2\to H^2$ is compact if and only if
	\[
	\lim_{|w|\to1}\frac{N_\varphi(w)}{-\log{|w|}}=0,
	\]
	where $N_\varphi(w)$ is the Nevanlinna counting function of $\varphi$ given by
	\(
	N_\varphi(w)=\sum_{z\in\varphi^{-1}(w)}\left(-\log|z|\right)
	\)
	for
	\(
	w\in\varphi(\mathbb{D})
	\) (counting multiplicities).
	The characterization for compactness of \(C_\varphi\) on \(H^p\) is independent of \(p\) for
	\(1\le p<\infty\). On \(H^\infty\), the criterion is
	strictly stronger: \(C_\varphi\) is compact on \(H^\infty\) if and only
	if \(\|\varphi\|_\infty<1\), see \cite{MR2618707}, \cite[Theorem 3.4]{MR5071188}.
	This contrast raises the question of whether an intermediate scale of
	Hardy-type spaces yields a corresponding scale of compactness criteria.
	Hardy--Orlicz spaces provide a natural setting for this question.
	Composition operators on these spaces were investigated in
	\cite{MR2681410}. 
	In particular, every analytic self-map \(\varphi\) of
	\(\mathbb{D}\) induces a bounded composition operator \(C_\varphi\) on
	\(H^\psi\) satisfying \(C_\varphi(HM^\psi)\subset HM^\psi\)
	\cite[Proposition 3.12]{MR2681410}.
	Compactness and weak compactness coincide for composition operators on 
the following non-reflexive Banach spaces of analytic functions:
\begin{itemize}
	\item the Hardy space \(H^1\) \cite{MR1180749};
	\item the space \(H^\infty\) and the disk
	algebra \(A(\mathbb{D})\) \cite{MR1389676,MR1441536,MR2186350};
	\item the Bloch space \(\mathcal{B}\) and the little Bloch space \(\mathcal{B}_0\) \cite{MR1628599,MR1273508};
	\item the Hardy--Orlicz space \(H^\psi\) when \(\psi\) satisfies the
	\(\Delta^0\)-condition \cite[Theorem 4.21]{MR2681410};
	\item the spaces \(\mathrm{BMOA}\) and \(\mathrm{VMOA}\) of analytic
	functions whose boundary values have bounded and vanishing mean
	oscillation, respectively \cite{MR3010794}.
\end{itemize}
	Lef\`evre et al. \cite{MR3096575} constructed a non-reflexive Hardy--Orlicz space $H^\psi$ and a lens map $\varphi$ such that $C_\varphi$ is weakly compact but not compact on $H^\psi$.
	
	This paper concerns the strict singularity of composition operators on $H^\psi$.  Recall that a bounded operator $T:X \to Y$ is strictly singular
	if there is no infinite-dimensional subspace $M$ of $X$ on which $T$ is bounded below.
	We refer to \cite{MR0500056,MR3526021} for more information about strictly singular operators. This notion was introduced by Kato in \cite{MR0107819}, and every compact operator is strictly singular.
	For $1\le p<q<\infty$, the canonical inclusion $\ell^p\hookrightarrow\ell^q$ is strictly singular by \cite[Theorem 2.1.9]{MR3526021}.
	It is not compact because the standard unit vectors $(e_n)$ in $\ell^p$ satisfy $\|e_m-e_n\|_{\ell^q}=2^{1/q}$ whenever $m\ne n$.
	Another example is the inclusion $J$ from the Hardy space $H^p$ into the Bergman space $A^{2p}$, $1\le p<\infty$; see \cite[Theorem 4.4]{MR3167479}.
	It is well known that the class of all strictly singular operators between Banach spaces X and Y forms a norm-closed operator ideal in the sense of Pietsch \cite{MR0519680}.
	It is natural to examine strict singularity for concrete operators.
	Laitila et al.
	proved that every noncompact composition operator on $H^p$,
	$1\leq p<\infty$, fixes a copy of $\ell^p$
	\cite[Theorem 1.2]{MR3695885}. 
	Recall that $T:X \to Y$ is said to fix a copy of a Banach space $Z$ if it
	is bounded below on a subspace of $X$ isomorphic to $Z$.
	In particular, strict singularity and
	compactness are equivalent for composition operators on $H^p$.
	Miihkinen \cite{MR3565369} obtained the same characterization for Volterra-type integral operators acting on $H^p$.
	Compactness and strict singularity also coincide for composition operators on 
	the following Banach spaces of analytic functions \cite{MR3695885}:
	\begin{itemize}
		\item the space \(H^\infty\);
		\item the Bergman space \(A^p\), \(1\le p<\infty\);
		\item the Bloch space \(\mathcal{B}\);
		\item the space \(\mathrm{BMOA}\).
	\end{itemize}
	In view of the above results, Laitila et al.\
	\cite[Problems 4.3(4)]{MR3695885} raised the question of
	whether there exist a Banach space $X$ of
	analytic functions on $\mathbb{D}$ and an analytic self-map
	$\varphi$ of $\mathbb{D}$ for which $C_\varphi$ is strictly
	singular but noncompact on $X$.
	In this connection they drew attention to the example of
	Lef\`evre et al. \cite{MR3096575} mentioned above.
	The example \cite[Theorem 4.1]{MR3096575} already gives an affirmative answer to this existence question: the corresponding composition operator is weakly compact and completely continuous, hence strictly singular (see \cite[Lemma 6.1]{MR0746499} or \cite[page 370]{MR2928321}), but it is noncompact.

	The growth of the Orlicz function $\psi$ determines
	whether the equivalence between strict singularity and
	compactness of composition operators on the classical
	Hardy spaces $H^p$ extends to the Hardy--Orlicz
	space $H^\psi$.

	\Cref{thm:operator-classification} characterizes
	strictly singular composition operators on $H^\psi$
	for an arbitrary Orlicz function $\psi$.
	We begin with two definitions.
	For an analytic self-map
	$\varphi:\mathbb{D}\to \mathbb{D}$, the pullback
	measure $\mu_\varphi$  on $\overline{\mathbb{D}}$ is
	defined by
	\[
	\mu_\varphi(E)
	=m\left((\varphi^*)^{-1}(E)\right)
	\]
	for every Borel set $E\subset\overline{\mathbb{D}}$.
	For $\xi\in\mathbb{T}$ and $0<h<1$, the pseudo-Carleson window \(S(\xi,h)\) and the Carleson function \(\rho_\varphi\) are defined by
	\begin{equation}\label{eq:S_rho}
		S(\xi,h)=\{z\in\overline{\mathbb{D}}:|z-\xi|<h\},
		\qquad
		\rho_\varphi(h)=\sup_{\xi\in\mathbb{T}}
		\mu_\varphi(S(\xi,h)).
	\end{equation}
	Compactness of $C_\varphi$ on $H^2$ together with weak
	compactness of $C_\varphi$ on $H^\psi$ completely
	characterizes strict singularity of $C_\varphi$ on $H^\psi$.
	Moreover, this characterization can be expressed entirely
	in terms of the Carleson function $\rho_\varphi$ and the
	Orlicz function $\psi$.

	\begin{theorem}\label{thm:operator-classification}
		Let $\psi$ be an Orlicz function
		and let $\varphi$ be an analytic self-map of ${\mathbb{D}}$.
		Then the following statements are equivalent:
		\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
			\item $C_\varphi$ is strictly singular on $H^\psi$.
			\item Both of the following conditions hold:
			\begin{align}
				&\lim_{h\to0}\frac{\rho_\varphi(h)}h=0;\tag{A}\label{eq:A}\\
				&\liminf_{h\to0}h\psi\left(
				\varepsilon\psi^{-1}(1/\rho_\varphi(h))\right)>0
				\quad\text{for every }\varepsilon>0.\tag{B}\label{eq:B}
			\end{align}
			\item $C_\varphi$ is compact on $H^2$ and
			$C_\varphi(H^\psi)\subset HM^\psi$.
			\item $C_\varphi$ is compact on $H^2$ and weakly compact on $H^\psi$.
		\end{enumerate}
	\end{theorem}

	Condition \eqref{eq:A} is the well-known Carleson measure
	characterization of compactness of composition operators on
	$H^2$, see \cite{MR783578}.
	Recall that an Orlicz function $\psi$ satisfies the
	$\Delta_2$-condition ($\psi\in\Delta_2$) if there exist
	constants $K>1$ and $t_0>0$ such that
	$\psi(2t)\leq K\psi(t)$ for all $t\geq t_0$.
	It satisfies the $\Delta^0$-condition ($\psi\in\Delta^0$)
	if there exists $\beta>1$ such that
	$\psi(\beta t)/\psi(t)\to\infty$ as $t\to\infty$,
	see \cite[Chapter 2]{MR2681410}.
	In particular, every power function $\psi(t)=t^p$,
	$1\leq p<\infty$, satisfies the $\Delta_2$-condition.
	It follows from \Cref{thm:operator-classification} that for
	every Orlicz function $\psi$ we have the implications
	\[
	\begin{aligned}
		C_\varphi\text{ is compact on }H^\psi
		& \Longrightarrow\
		C_\varphi\text{ is strictly singular on }H^\psi\\
		& \Longrightarrow\
		C_\varphi\text{ is weakly compact on }H^\psi.
	\end{aligned}
	\]
	The second implication cannot be reversed in general.
	Indeed, for $1<p<\infty$, every bounded operator on $H^p$
	is weakly compact by reflexivity, whereas the identity
	operator on $H^p$ is a composition operator which is
	not strictly singular.
	On the other hand, Lef\`evre et al.\
	\cite[Theorem 4.21]{MR2681410} have shown that weak
	compactness and compactness coincide for composition
	operators on $H^\psi$ whenever $\psi$ satisfies the
	$\Delta^0$-condition.
	Thus, under this growth condition, all three properties
	are equivalent for composition operators on $H^\psi$.
	In particular, we obtain the following analogue of
	\cite[Corollary 1.3]{MR3695885}.

	\begin{corollary}\label{cor:strictly_singular_iff_compact}
		Let $\psi \in \Delta^0$ and $\varphi:\mathbb{D}\to\mathbb{D}$ be analytic. Then $C_\varphi$ is strictly singular on $H^\psi$ if and only if $C_\varphi$ is compact on $H^\psi$.
	\end{corollary}

	We denote by $\mathcal{S}_c(H^\psi)$ and $\mathcal{K}_c(H^\psi)$
	the classes of strictly singular and compact composition operators
	on $H^\psi$, respectively.
	Clearly, $\mathcal{K}_c(H^\psi)\subset\mathcal{S}_c(H^\psi)$
	for every Orlicz function $\psi$.
	Note, however, that \Cref{cor:strictly_singular_iff_compact}
	together with \cite[Corollary 1.3]{MR3695885} implies that
	the two classes coincide whenever $\psi$ satisfies the
	$\Delta^0$-condition or $\psi(t)=t^p$ for some $1\leq p<\infty$.
	It is worth noting that the growth of the Orlicz functions
	in these two cases is quite different.
	Indeed, for the power functions the ratio $\psi(at)/\psi(t)$
	is constant for each fixed $a>1$, whereas for
	$\psi\in\Delta^0$ this ratio tends to infinity as $t\to\infty$
	for some $a>1$.
	These observations raise the question of whether it is possible
	to characterize explicitly, in terms of the growth of $\psi$,
	those Hardy--Orlicz spaces $H^\psi$ on which every strictly
	singular composition operator is compact.
	It turns out that condition \ref{cond:C} in
	\Cref{thm:growth-classification} below provides precisely such
	a characterization.
		
	\begin{theorem}\label{thm:growth-classification}
		Let $\psi$ be an Orlicz function. Then 
		\[
		\mathcal S_c(H^\psi)=\mathcal K_c(H^\psi)
		\]
		if and only if \(\psi\) satisfies the following condition:
		\begin{enumerate}[label=\textup{(C)},leftmargin=*,nosep]
			\item\label{cond:C} For every $a>1$
			and every sequence \((x_n)\) with $x_n\to\infty$ and ${\psi(ax_n)}/{\psi(x_n)}\to\infty$ as \(n \to \infty\), there
			are constants $b,d>1$, $c>0$, a subsequence $(x_{n_k})$
			and a sequence \((y_k)\) with  $y_k\to\infty$ and \({\psi(y_k/b)}/{\psi(y_k)}\to0\)  such that
			\begin{equation*}
				y_k\leq x_{n_k},\qquad
				\frac{\psi(dy_k)}{\psi(y_k)}\geq c\frac{\psi(ax_{n_k})}{\psi(x_{n_k})}\qquad(k\in\mathbb{N}).
			\end{equation*}
		\end{enumerate}
	\end{theorem}

	\begin{remark}

		In condition \ref{cond:C}, the constants may be chosen to satisfy $b=2$ and $c=1$.
		In fact,
		choose an integer $r$
		with $2^r\geq b$. Then
		\[
		\prod_{j=0}^{r-1}\frac{\psi(y_k/2^{j+1})}{\psi(y_k/2^j)}
		=\frac{\psi(y_k/2^r)}{\psi(y_k)}\leq \frac{\psi(y_k/b)}{\psi(y_k)}\to0.
		\]
		Choose integers \(0 \le j_k \le r-1\) such that
		\[
		\frac{\psi\big(y_k / 2^{j_k+1}\big)}{\psi\big(y_k / 2^{j_k}\big)} \le \frac{\psi\big(y_k / 2^{j+1}\big)}{\psi\big(y_k / 2^{j}\big)}
		\]
		for all integers \(0 \le j \le r-1\).
		Then \[\frac{\psi\big(y_k / 2^{j_k+1}\big)}{\psi\big(y_k / 2^{j_k}\big)} \to 0.\]
		Choose an integer \(0 \le j' \le r-1\) such that
		\(
		\{k : j_k = j'\}
		\)
		is infinite.
		Restrict to this infinite index set and relabel. Put $z_k=y_k/2^{j'}$.
		Then $z_k\to\infty$,
		$z_k\leq x_{n_k}$, ${\psi(z_k/2)}/{\psi(z_k)}\to0$, and
		\[
		\frac{\psi(2^{j'}dz_k)}{\psi(z_k)}=\frac{\psi(dy_k)}{\psi(z_k)}
		\geq \frac{\psi(dy_k)}{\psi(y_k)}\geq c\frac{\psi(ax_{n_k})}{\psi(x_{n_k})}.
		\]
		Let $\lambda = \max\{1,c^{-1}\}$ and choose
		$d'\geq\lambda2^{j'}d$. Then
		$\frac{\psi(d'z_k)}{\psi(z_k)}\geq\lambda \frac{\psi(2^jdz_k)}{\psi(z_k)}\geq \frac{\psi(ax_{n_k})}{\psi(x_{n_k})}$.
	\end{remark}

	In view of \Cref{thm:growth-classification},
	\Cref{cor:strictly_singular_iff_compact} implies that every
	Orlicz function satisfying the $\Delta^0$-condition also
	satisfies condition \ref{cond:C}.
	Similarly, it follows from \cite[Corollary 1.3]{MR3695885}
	that condition \ref{cond:C} holds for the power functions
	$\psi(t)=t^p$, $1\leq p<\infty$.
	As a generalization of the latter observation, we show that
	condition \ref{cond:C} holds for every Orlicz function
	satisfying the $\Delta_2$-condition.
	It is worth noting that although the $\Delta_2$-condition
	and the $\Delta^0$-condition are mutually exclusive, either
	of them suffices to ensure that condition \ref{cond:C} holds.
	The converse, however, fails.
	Indeed, as \Cref{prop:oscillating-example} below shows,
	condition \ref{cond:C} may hold even when
	$\psi$ satisfies neither the $\Delta_2$-condition nor the
	$\Delta^0$-condition.
	For completeness, we give a direct proof of the following
	proposition.
	
	\begin{proposition}\label{prop:delta02}
		If \(\psi\in\Delta_2 \cup \Delta^0\), then \(\psi
		\) satisfies condition \ref{cond:C}.
	\end{proposition}
	
	\begin{proof}
		Suppose $\psi\in\Delta_2$, with constants $K,x_0$. Fix
		$a>1$ and choose $r\in\mathbb N$ with $a\leq2^r$.
		For $x\geq x_0$ and \(0\leq j<r\), we have
		\(2^jx\geq x_0\). Then
		\[
		\psi(ax)\leq\psi(2^rx)
		\leq K\psi(2^{r-1}x)\leq\cdots\leq K^r\psi(x).
		\]
		Thus ${\psi(ax_n)}/{\psi(x_n)} \leq K^r$.
		Therefore, \(
		{\psi(ax_n)}/{\psi(x_n)}\not\to\infty
		\) for every $a>1$ and \((x_n)\) with \(x_n\to\infty\),
		so \ref{cond:C} holds.
		
		Suppose $\psi\in\Delta^0$ and choose $\beta>1$ with ${\psi(\beta x)}/{\psi(x)}\to\infty$.
		Then $\psi(x/\beta)/\psi(x)\to0$ as $x\to\infty$.
		For each $a>1$ and each sequence $(x_n)$ as in \ref{cond:C}, take
		$n_k=k$, $y_k=x_k$, $b=\beta$, $d=a$ and $c=1$.
	\end{proof}
	
	Laitila et al. \cite[Corollary 1.3]{MR3695885} have shown
	that condition \eqref{eq:A} characterizes the strictly singular
	composition operators on $H^p$ for $1\leq p<\infty$.
	As an application of
	\Cref{thm:operator-classification,thm:growth-classification},
	we are able to extend this characterization to the
	Hardy--Orlicz spaces $H^\psi$ whenever $\psi$ satisfies
	the $\Delta_2$-condition.
	In fact, in this case condition \eqref{eq:B} is automatically
	satisfied for every analytic self-map $\varphi$ of $\mathbb{D}$.
	It is of particular interest to determine what happens
	when $\psi$ fails to satisfy the $\Delta_2$-condition.
	It turns out that in this case condition \eqref{eq:B} alone
	characterizes both the strictly singular and the weakly compact
	composition operators on $H^\psi$.
	More precisely, we have the following result.
	
	\begin{theorem}\label{cor:delta}
		Let $\psi$ be an Orlicz function and let $\varphi$ be an analytic self-map of $\mathbb{D}$.
		\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
			\item If $\psi\in\Delta_2$, then condition \eqref{eq:B} holds and the following statements are equivalent: $C_\varphi$ is strictly singular on
			$H^\psi$; $C_\varphi$ is compact on $H^\psi$; and condition \eqref{eq:A} holds.
			\item If $\psi\notin\Delta_2$, then
			the following statements
			are equivalent:
			$C_\varphi$ is strictly singular
			on $H^\psi$;
			$C_\varphi$ is weakly compact on $H^\psi$;
			and condition \eqref{eq:B} holds.
		\end{enumerate}
	\end{theorem}
	
	The organization of the paper is as follows.
	In \Cref{Preliminaries} we establish a maximal function estimate
	which is uniform in the choice of the Orlicz function and collect
	some preliminary results concerning equivalent Orlicz functions
	and Carleson measures.
	The proofs of \Cref{thm:operator-classification,cor:delta}
	are given in \Cref{sec:operator-proof}.
	The arguments establishing the necessity of conditions
	\eqref{eq:A} and \eqref{eq:B} for strict singularity
	are somewhat different.
	If \eqref{eq:A} fails, a perturbation argument yields an
	infinite-dimensional subspace of $H^\psi$ on which
	$C_\varphi$ is bounded below.
	If \eqref{eq:B} fails, we are able to show more specifically
	that $C_\varphi$ fixes a copy of $c_0$ in $H^\psi$.
	\Cref{sec:growth-proof} is devoted to the proof of
	\Cref{thm:growth-classification}.
	The main difficulty in establishing the necessity of
	condition \ref{cond:C} lies in constructing, for each Orlicz
	function $\psi$ failing this condition, an analytic self-map
	$\varphi$ of $\mathbb{D}$ whose Carleson function
	$\rho_\varphi$ satisfies both \eqref{eq:A} and \eqref{eq:B}
	but fails the compactness criterion for $H^\psi$.
	Finally, in \Cref{sec:examples-remarks} we show by means of
	an example that condition \ref{cond:C} may hold even
	when $\psi$ satisfies neither $\Delta_2$ nor $\Delta^0$.
	We also show that, for each integer $k\geq 2$, there exists
	a Hardy--Orlicz space $H^\psi$ on which the lens map
	$\varphi_{1/k}$ induces a strictly singular but noncompact
	composition operator $C_{\varphi_{1/k}}$.

	\section{Preliminaries}\label{Preliminaries}

	Let $\chi_E$ denote the characteristic function of a measurable set $E$.
	Write \(\{g < s\} := \{x : g(x) < s\}\) for every real number \(s\) and every real-valued function \(g\).
	Denote the cardinality of a set \(A\) by \(\#A\).
	
	For $f\in H^1$, define the nontangential maximal function by
	\[
	\mathcal Nf(\zeta)=\sup\{|f(z)|:z\in{\mathbb{D}},\
	|z-\zeta|<3(1-|z|)\},\qquad \zeta\in\mathbb{T}.
	\]
	See \cite[page 43]{MR2681410}.

	\begin{lemma}
		\label{lem:uniform-maximal-expanded}
		There are constants $K_0\geq1$, $C_0>0$ such that
		\begin{equation}\label{eq:maximal}
			\int_{\mathbb{T}} \psi(\mathcal Nf/K_0)dm
			\leq C_0\int_{\mathbb{T}} \psi(|f^*|)dm
		\end{equation}
		for every Orlicz function $\psi$ and every
		$f\in H^1$. 
	\end{lemma}
	
	\begin{proof}
		Put $g=|f^*|^{1/2}$ and $\Psi(s)=\psi(s^2)$. Then $\Psi$ is an Orlicz function, and convexity gives
		\begin{equation}\label{eq:quadratic-scaling-expanded}
			\Psi(s)\leq(s/t)^2\Psi(t)\qquad(0\leq s\leq t).
		\end{equation}
		Let $\mathcal M$ be the centered Hardy--Littlewood maximal operator on $\mathbb T$.
		Thus $\mathcal Mu(\zeta)$ is the supremum of the averages of $|u|$ over all arcs
		of positive length centered at $\zeta$, including $\mathbb T$ itself.
		By the Hardy--Littlewood maximal theorem, there is an absolute constant $C_M$ such that
		\[
		m\{\mathcal Mu>s\}\leq \frac{C_M}{s}\|u\|_1
		\qquad (u\in L^1(\mathbb T), s>0).
		\]

		Write $P_z[g]=\int_{\mathbb T}P_z(\xi)g(\xi) dm(\xi)$, where
		$P_z(\xi)=(1-|z|^2)/|\xi-z|^2$.
		Let $|z-\zeta|<3(1-|z|)$ and write $r=|z|$ and $w=r\zeta$.
		Then $|z-w|<4(1-r)$ and $|\xi-z|\geq1-r$ for $\xi\in\mathbb T$.
		Thus $|\xi-w|\leq5|\xi-z|$, so $P_z(\xi)\leq25P_w(\xi)$.
		By subharmonicity of $|f|^{1/2}$, we have
		$|f(z)|^{1/2}\leq P_{z/R}[|f_R|^{1/2}]$ for $r<R<1$.
		Since $\||f_R|^{1/2}-g\|_2^2\leq\|f_R-f^*\|_1\to0$ as $R\uparrow1$, we obtain
		\[
		|f(z)|^{1/2}\leq P_z[g]\leq25P_{r\zeta}[g]\leq25\mathcal Mg(\zeta).
		\]
		The last inequality follows from the layer-cake formula, since the nonempty
		superlevel sets of $P_{r\zeta}$ are arcs centered at $\zeta$ or the whole circle
		and $\int_{\mathbb T}P_{r\zeta} dm=1$.
		Hence $\mathcal Nf\leq C_P(\mathcal Mg)^2$ with $C_P=25^2$.

		For $s>0$, we have $\mathcal M(g\chi_{\{g\leq s\}})\leq s$.
		By subadditivity and the weak $(1,1)$ estimate above,
		\[
		m\{\mathcal Mg>2s\}
		\leq m\{\mathcal M(g\chi_{\{g>s\}})>s\}
		\leq\frac{C_M}{s}\int_{\{g>s\}}g dm.
		\]
		The distribution function formula and Tonelli's theorem give
		\[
		\int\Psi(\mathcal Mg/2) dm
		\leq C_M\int_{\mathbb{T}} g(\zeta)\int_0^{g(\zeta)}\frac{\Psi'(s)}s ds dm(\zeta).
		\]
		Thus integration by parts, followed by \eqref{eq:quadratic-scaling-expanded}, yields
		\[
		\int_0^t\frac{\Psi'(s)}s ds
		=\frac{\Psi(t)}t+\int_0^t\frac{\Psi(s)}{s^2} ds
		\leq\frac{2\Psi(t)}t.
		\]
		Hence
		$\int\Psi(\mathcal Mg/2) dm\leq2C_M\int\Psi(g) dm$.
		Let $K_0=4C_P$ and $C_0=2C_M$.
		Since $\psi(\mathcal Nf/K_0)\leq\Psi(\mathcal Mg/2)$ and
		$\Psi(g)=\psi(|f^*|)$, the asserted estimate follows. 
	\end{proof}
	
	The space $c_0$ is the space of null sequences equipped with canonical unit vectors
	$e_n$. 
	Use $c_{00}$ to denote the
	subspace of all sequences of scalars $\alpha = (\alpha_n)_{n=1}^\infty$ such that $\alpha_n = 0$ except for
	finitely many $n$.
	We write
	$[x_n]$ for the closed linear span of a sequence $(x_n)$.
	Recall that $(x_n)$ is equivalent to $(e_n)$
	if there are $a,b>0$ such that
	\begin{equation*}
		a\|\alpha\|_\infty\leq\left\|\sum_n\alpha_nx_n\right\|
		\leq b\|\alpha\|_\infty\qquad(\alpha\in c_{00}).
	\end{equation*}
	Equivalently, $e_n\mapsto x_n$ extends to an isomorphism of $c_0$
	onto $[x_n]$.

	The lemma below is a simple consequence of
	the Bessaga--Pe\l czy\'nski selection principle
	(see \cite[Corollary C.1]{MR0115069} or \cite[Proposition 1.3.10]{MR3526021}).
	It is also stated in Remark 1 following \cite[Theorem 3.4]{MR0270122}.
	
	\begin{lemma}\label{lem:c0image}
		Let \(Y\) be a Banach space and let \(T\colon c_0\to Y\) be bounded. If
		\[
		\inf_{n}\|Te_n\|>0,
		\]
		then $(Te_n)$ has a subsequence equivalent to \((e_n)\).
	\end{lemma}

	\subsection{Equivalent Orlicz functions}
	Recall that Orlicz functions $\psi$ and $\omega$ are
	equivalent, denoted by $\psi\sim\omega$, if there are
	$K\geq1$ and $t_0>0$ such that
	\(
	\psi(t/K)\leq\omega(t)\leq\psi(Kt)
	\)
	for all \(t\geq t_0\),
	see \cite[Definition 2.1.7]{MR3931352}.
	Note that \(\psi + \operatorname{id} \sim\psi\)
	by setting $K = 2\left(1+\psi^{-1}(1)\right)$ and $t_0 = \psi^{-1}(1)$, and
	\(a\psi \sim \psi\) with \(a>0\)
	by putting $K = \max\{a, a^{-1}\}$ and $t_0 = 1$.

	\begin{proposition}\label{prop:equivalent-norms}
		Let $\psi$, \(\omega\) be Orlicz functions with $\psi\sim\omega$. Then
		\begin{equation}\label{eq:f_omega_psi}
			\frac{\|f\|_\omega}{K\big(1+\omega(t_0)\big)} \le \|f\|_\psi \le K\big(1+\omega(t_0)\big)\|f\|_\omega
		\end{equation}
		for all \(f\in H(\mathbb{D})\). Consequently,
		\(H^\psi=H^\omega\) and \(HM^\psi=HM^\omega\) with equivalent norms.	
	\end{proposition}

	\begin{proof}
		Choose $K,{t_0}$ by the definition of $\psi\sim\omega$. Then for all $t\geq0$,
		\[
		\omega(t)\leq\omega({t_0})+\psi(Kt),\qquad
		\psi(t)\leq\psi({t_0})+\omega(Kt).
		\]
		If $\int\psi(|g|/\lambda) dm\leq1$,
		then
		$\int\omega(|g|/(K\lambda)) dm\leq\omega({t_0})+1$,
		so $\|g\|_\omega\leq (1+\omega({t_0}))K\lambda$.
		Taking $\lambda\to\|g\|_\psi$,
		we have
		\(\|g\|_\omega\leq K(1+\omega({t_0}))\|g\|_\psi\).
		Similarly, \(\|g\|_\psi\leq K(1+\psi({t_0}))\|g\|_\omega\).
		For \(f\in H(\mathbb{D})\), setting $g=f_r$ and taking the supremum over $0<r<1$
		gives \eqref{eq:f_omega_psi}.
		For every $A>0$, we have
		\begin{align*}
			\int\omega(A|g|) dm &\leq\omega({t_0})+\int\psi(KA|g|) dm,\\
			\int\psi(A|g|) dm &\leq\psi({t_0})+\int\omega(KA|g|) dm.
		\end{align*}
		Thus $HM^\psi=HM^\omega$.
	\end{proof}

	\begin{corollary}\label{prop:regularization-expanded}
		Let \(\varphi:\mathbb{D}\to\mathbb{D}\) be analytic and
		let $\psi$, \(\omega\) be Orlicz functions with $\psi\sim\omega$. Then
		the following statements hold.
		\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
			\item $C_\varphi$ is compact on $H^\psi$ if and only if it is compact on $H^\omega$.
			\item\label{sspsi} $C_\varphi$ is strictly singular on $H^\psi$ if and only if it is strictly singular on $H^\omega$.
			\item\label{wcpsi} $C_\varphi$ is weakly compact on $H^\psi$ if and only if it is weakly compact on $H^\omega$.
			\item\label{HHMpsi} $C_\varphi(H^\psi)\subset HM^\psi$ if and only if $C_\varphi(H^\omega)\subset HM^\omega$.
		\end{enumerate}
	\end{corollary}

	\begin{proposition}\label{prop:equivalence}
		Let $\psi$ and $\omega$ be Orlicz functions with
		\(\psi\sim\omega\). Then \(\psi\) satisfies \ref{cond:C} if and only if \(\omega\)
		satisfies \ref{cond:C}.
	\end{proposition}
	
	\begin{proof}
		Choose $K,t_0$ as in the definition of $\psi\sim\omega$.
		We discard finitely many initial terms and relabel whenever
		necessary to ensure that the arguments of the inverse functions are positive
		and that the comparisons below hold.
		Assume \(\psi\) satisfies \ref{cond:C} and fix $a > 1$
		and \((x_n)\) with $x_n\to\infty$ and 
		${\omega(ax_n)}/{\omega(x_n)}\to\infty$. Put
		$x_n'=\psi^{-1}(\omega(x_n))$. Then
		\(x_n'\to\infty\) as \(n \to \infty\) and
		$x_n/K\leq x_n'\leq Kx_n$ for all sufficiently large $n$. 
		Choose $a'\geq K^2a$. Then
		\[
		\frac{\psi(a'x_n')}{\psi(x_n')}
		=\frac{\psi(a'x_n')}{\omega(x_n)}
		\geq\frac{\psi(Kax_n)}{\omega(x_n)}
		\geq\frac{\omega(ax_n)}{\omega(x_n)}\to\infty.
		\]
		Hence there
		are  $b,d>1$, $c>0$, a subsequence $(x_{n_k}')$
		and a sequence \((y_k)\) with  $y_k\to\infty$ and \({\psi(y_k/b)}/{\psi(y_k)}\to0\)  such that
		\begin{equation*}
			y_k\leq x_{n_k}',\qquad
			\frac{\psi(dy_k)}{\psi(y_k)}\geq c\frac{\psi(a'x_{n_k}')}{\psi(x_{n_k}')}\qquad(k\geq1).
		\end{equation*}
		Put $\widetilde y_k=\omega^{-1}(\psi(y_k))$.
		Then $\widetilde y_k\to\infty$, $y_k/K\leq\widetilde y_k\leq Ky_k$ and
		$\widetilde y_k\leq x_{n_k}$ since $\psi(y_k)\leq\omega(x_{n_k})$.
		Choose $b'\geq K^2b$ and $d'\geq K^2d$. 
		Then \(K\widetilde y_k/b'\leq K^2y_k/b'\leq y_k/b\) and 
		\(d'\widetilde y_k/K\geq d'y_k/K^2\geq dy_k.\)
		For all sufficiently large $k$,
		\[
		\frac{\omega(\widetilde y_k/b')}{\omega(\widetilde y_k)}
		\leq\frac{\psi(K\widetilde y_k/b')}{\psi(y_k)}
		\leq\frac{\psi(y_k/b)}{\psi(y_k)}\to0,
		\]
		\[
		\frac{\omega(d'\widetilde y_k)}{\omega(\widetilde y_k)}
		= \frac{\omega(d'\widetilde y_k)}{\psi(y_k)}
		\ge \frac{\psi(d'\widetilde y_k/K)}{\psi(y_k)}
		\ge \frac{\psi(dy_k)}{\psi(y_k)}
		\ge c \frac{\psi(a'x_{n_k}')}{\psi(x_{n_k}')}
		\ge c \frac{\omega(a x_{n_k})}{\omega(x_{n_k})}.
		\]
		Thus $\omega$ satisfies \ref{cond:C}. Conversely, the defining inequalities at
		$t/K$ and $Kt$ give $\omega(t/K)\leq\psi(t)\leq\omega(Kt)$ for $t\geq Kt_0$,
		so we may interchange $\psi$ and $\omega$.
	\end{proof}

	\subsection{Carleson measures}

	A finite positive Borel measure $\nu$ on $\overline{\mathbb{D}}$ is a Carleson measure if
	$$\sup_{0<h<1} \frac{\rho_\nu(h)}{h} < \infty,$$
	and it is a vanishing Carleson measure if
	\[
	\lim_{h\to 0} \frac{\rho_\nu(h)}{h} = 0,
	\]
	where \(\rho_\nu(h) = \sup_{\zeta\in\mathbb{T}} \nu(S(\zeta,h)).\)
	It is known that
	the pullback measure $\mu_\varphi$ is a Carleson measure.

	\begin{lemma}\label{lem:modcompact}
		Let $\Psi$ be an Orlicz function and let $\mu$ be a vanishing Carleson
		measure on $\overline{\mathbb{D}}$.
		Suppose that $(f_n)$ is a bounded sequence in $H^\Psi$ converging to zero
		uniformly on compact subsets of ${\mathbb{D}}$. Then there is a constant $K>0$ such that
		\[
		\int_{\overline{\mathbb{D}}}\Psi\left(\frac{|f_n|}{K}\right) d\mu\to0.
		\]
	\end{lemma}
	
	\begin{proof}
		For $0<h<1$, we can cover $\mathbb T$ by $\lceil 2\pi/h\rceil$ arcs of angular
		length at most $h$, each contained in a window $S(\xi,h)$. Hence
		$\mu(\mathbb T)\leq\lceil 2\pi/h\rceil\rho_\mu(h)\to0$ as $h\downarrow0$.
		For $0<h<1$ and $\xi\in\mathbb T$, put
		\[
		W(\xi,h)=\{z\in\overline{\mathbb D}:1-h<|z|\leq1, |\arg(z\overline\xi)|<h\}.
		\]
		Recall that $\rho_\mu$ is defined using the windows $S$ in \eqref{eq:S_rho}. Set
		\[
		\|\mu\|_{\mathrm{Carl}}=\mu(\overline{\mathbb D})+
		\sup_{0<s<1}\frac{\rho_\mu(s)}{s},\qquad
		K_\mu^W(h)=\sup_{0<s\leq h}\sup_{\xi\in\mathbb T}
		\frac{\mu(W(\xi,s))}{s}.
		\]
		If $0<s<1/2$, then $W(\xi,s)\subseteq S(\xi,2s)$ by the triangle inequality.
		Thus $\mu(W(\xi,s))\leq\rho_\mu(2s)\leq2s\|\mu\|_{\mathrm{Carl}}$.
		If $1/2\leq s<1$, then $\mu(W(\xi,s))\leq\mu(\overline{\mathbb D})\leq2s\|\mu\|_{\mathrm{Carl}}$.
		It follows that $K_\mu^W(h)\leq2\|\mu\|_{\mathrm{Carl}}$ for $0<h<1$.
		Applying \cite[Theorem 4.13]{MR2681410} to $f\in H^1$ and letting
		$h\uparrow1$, we obtain, for every $t>0$,
		\[
		\mu\{z\ne0:|f(z)|>t\}
		\leq4\pi\|\mu\|_{\mathrm{Carl}} m\{\mathcal Nf>t\}.
		\]
		If $|f(0)|>t$, then $\mathcal Nf>t$ throughout ${\mathbb{T}}$.
		Consequently,
		\[
		\mu\{|f|>t\}
		\leq(4\pi+1)\|\mu\|_{\mathrm{Carl}} m\{\mathcal Nf>t\}.
		\]
		The distribution function formula and \eqref{eq:maximal} imply, for \(\|f\|_\Psi\leq1\),
		\[
		\int\Psi(|f|/K_0) d\mu
		\leq(4\pi+1)C_0\|\mu\|_{\mathrm{Carl}}.
		\]
		Put $\mu_r=\mu|_{\{|z|>r\}}$. Then
		$\mu_r(\overline{\mathbb D})\to\mu(\mathbb T)=0$ as $r\uparrow1$.
		For a given $\varepsilon>0$, choose $\delta>0$ so that
		$\rho_\mu(h)/h\leq\varepsilon$ for $h<\delta$. It follows that
		\[
		\limsup_{r\to1}\|\mu_r\|_{\mathrm{Carl}}\leq\limsup_{r\to1}\left(\mu_r(\overline{\mathbb{D}})+
		\max\{\varepsilon,\mu_r(\overline{\mathbb{D}})/\delta\}\right)= \varepsilon.
		\]
		As $\varepsilon>0$ is arbitrary, $\|\mu_r\|_{\mathrm{Carl}}\to0$.
		Suppose that $\|f_n\|_\Psi\leq1$. Decompose the integral over $|z|\leq r$ and
		its complement to obtain
		\[
		\int\Psi(|f_n|/K_0) d\mu
		\leq\mu(\overline{\mathbb{D}})\Psi\left(
		\frac{\sup_{|z|\leq r}|f_n(z)|}{K_0}\right)
		+(4\pi+1)C_0\|\mu_r\|_{\mathrm{Carl}}.
		\]
		For a fixed \(r\), the first term tends to zero by locally uniform
		convergence and continuity of the Orlicz function at zero.
		Letting $r\uparrow1$ proves the claim in this case.
		For a general bounded sequence $(f_n)$, set $B=\max\{1,\sup_n\|f_n\|_\Psi\}$.
		Apply the preceding estimate to $(f_n/B)$ and take $K=BK_0$.
	\end{proof}

	The lemma below is from \cite[Theorem 4.19]{MR2681410}.
	
	\begin{lemma}\label{lem:Theorem4.19}
		There exists a constant \(k_1>0\) such that, for every analytic self-map \(\varphi:\mathbb{D}\to\mathbb{D}\),
		\[
		\mu_\varphi\big(S(\xi,\varepsilon h)\big) \le k_1 \varepsilon   \mu_\varphi\big(S(\xi,h)\big)
		\]
		for every \(0<h<1-|\varphi(0)|\), \(0<\varepsilon<1\) and \(\xi\in\mathbb{T}\).
	\end{lemma}

	\begin{lemma}\label{lem:same-scale}
		There exists \(c \geq 1\) such that,
		for every analytic self-map $\varphi : \mathbb D \to \mathbb{D}$, there exists  
		$0 < h_\varphi < 1$
		for which
		\begin{equation}\label{eq:muphik1}
			\frac{\rho_\varphi(s)}s\leq c\frac{\rho_\varphi(t)}t
			\qquad(0<s\leq t<h_\varphi).
		\end{equation}
		
	\end{lemma}
	
	\begin{proof}
		Let $c=\max\{1,k_1\}$ and $h_\varphi=(1-|\varphi(0)|)/2$.
		For $0<s<t<h_\varphi$, apply \Cref{lem:Theorem4.19} with $h=t$
		and $\varepsilon=s/t$ and take the supremum over $\xi\in\mathbb T$
		to obtain \eqref{eq:muphik1}. The case $s=t$ follows from $c\geq1$.
	\end{proof}

	\section{Proofs of \texorpdfstring{\Cref{thm:operator-classification} and \ref{cor:delta}}{Theorem \getrefnumber{thm:operator-classification} and \getrefnumber{cor:delta}}}\label{sec:operator-proof}
	
	Throughout this section, \(\psi\) denotes an Orlicz function, \(\varphi\) an analytic self-map of \(\mathbb D\), \(\Psi(t) = \psi(t) + t\), and \(\mu = \mu_\varphi\).
	For $0<\eta<1$, we put
	\(U_\eta = \eta^{-1}\Psi\) and
	\[
	R_\eta = \sup_{0<h<h_0}
	\frac{\Psi^{-1}(\eta/h)}{\Psi^{-1}(1/\rho_\varphi(h))},
	\]
	where \(h_0 = {(1-|\varphi(0)|)}/{2}\).
	Note that
	\[ \|f\|_\Psi \le \|f\|_{U_\eta} \le \eta^{-1}\|f\|_\Psi\]
	for each \(f\).
	In fact, 
	we have 
	$\|f\|_\Psi\leq\|f\|_{U_\eta}$
	since $\Psi\leq U_\eta$.
	For every $\lambda>\|f\|_\Psi$,
	\[
	\int U_\eta\left(\frac{|f^*|}{\lambda/\eta}\right)dm	=\eta^{-1}\int\Psi\left(\frac{\eta|f^*|}{\lambda}\right)dm
	\leq\int\Psi(|f^*|/\lambda)dm\leq1.
	\]
	Then
	\(\|f\|_{U_\eta}\leq\lambda/\eta\).
	Letting \(\lambda \to \| f\|_\Psi\) gives
	\(\|f\|_{U_\eta}\leq \eta^{-1}\|f\|_\Psi\).
	\Cref{prop:equivalent-norms} implies that
	\(C_\varphi : H^{U_\eta} \to H^\Psi\) is bounded.
	Let \(N_\eta\) denote its operator norm.
	Since the closed unit ball of $H^{U_\eta}$ is
	\[
	B_\eta=\left\{f \in H^\Psi:\int\Psi(|f^*|) dm\leq\eta\right\},
	\]
	we have \( B_{\eta_1}\subset B_{\eta_2} \) and \( N_{\eta_1}\le N_{\eta_2} \) for \(\eta_1\leq\eta_2\).

	For \(0<h<1\), set
	\[
	K_\varphi(h)=\sup_{0<t\le h}\frac{\rho_\varphi(t)}{t},
	\]
	where \(\rho_\varphi\) is defined by \eqref{eq:S_rho}.

	\begin{proposition}\label{prop:comparison}
		Each of the following conditions is equivalent to \eqref{eq:B}:
		\begin{align}
			&\lim_{\eta\to0}N_\eta=0;\tag{B1}\label{eq:B1}\\
			&\lim_{\eta\to0}R_\eta=0.\tag{B2}\label{eq:B2}\\
			&\liminf_{h\to0}h\Psi\left(
			\varepsilon\Psi^{-1}(1/\rho_\varphi(h))\right)>0
			\quad\text{for every }\varepsilon>0.\tag{B\('\)}\label{eq:B'}
		\end{align}
	\end{proposition}
	
	\begin{proof}
		\eqref{eq:B1} \(\implies\) \eqref{eq:B2}.
		For $\xi\in{\mathbb{T}}$ and $0<h<h_0$, put
		\begin{equation}\label{eq:u_xi_h}
			u_{\xi,h}(z)=\left(\frac h{1-(1-h)\overline\xi z}\right)^2,
			\qquad z \in \overline{\mathbb{D}}.
		\end{equation}
		Then $\int_{\mathbb{T}}|u_{\xi,h}| dm=h/(2-h)\leq h$.
		If \(|z|\leq1\), then
		\(|1-(1-h)\overline\xi z|\geq1-(1-h)|z|\geq h\).
		Thus $|u_{\xi,h}|\leq1$.
		We have $\|\Psi^{-1}(\eta/h)u_{\xi,h}\|_{U_\eta}\leq1$,
		since
		\[
		\int_{\mathbb{T}} U_{\eta}\big(\Psi^{-1}(\eta/h) |u_{\xi,h}|\big) dm
		\le
		U_{\eta}\big(\Psi^{-1}(\eta/h)\big)\int_{\mathbb{T}} |u_{\xi,h}| dm
		\le 1.
		\]
		If $z\in S(\xi,h)$,
		then \(|1-(1-h)\overline\xi z|\leq|\xi-z|+h|z|<2h\). Hence
		\(|u_{\xi,h}|>1/4\) on $S(\xi,h)$. 
		For every $\lambda>N_\eta$, we have
		\begin{align*}
			\mu_\varphi(S(\xi,h))\Psi\!\left(\frac{\Psi^{-1}(\eta/h)}{4\lambda}\right)
			&\leq\int\Psi\!\left(\frac{\Psi^{-1}(\eta/h)|u_{\xi,h}|}{\lambda}\right)d\mu_\varphi\\
			&=\int_\mathbb{T}\Psi\!\left(
			\frac{|(C_\varphi(\Psi^{-1}(\eta/h)u_{\xi,h}))^*|}{\lambda}\right)dm\leq1.
		\end{align*}
		Taking the supremum over  $\xi\in{\mathbb{T}}$ implies
		\[\rho_\varphi(h)\Psi\!\left(\frac{\Psi^{-1}(\eta/h)}{4\lambda}\right) \leq 1,\]
		so $\Psi^{-1}(\eta/h)/\Psi^{-1}(1/\rho_\varphi(h))\leq4\lambda$.
		Taking the supremum over $h$
		and letting $\lambda\to N_\eta$,
		we have \(R_\eta\leq4N_\eta\), which proves \eqref{eq:B1} \(\implies\) \eqref{eq:B2}.
		
		\eqref{eq:B2} \(\implies\) \eqref{eq:B1}.
		Put \(t_0=h_0/4\)
		and $k=\max\{1,k_1\}$, where \(k_1\) is 
		given in \Cref{lem:Theorem4.19}.
		Fix \(0<t<t_0\). Then
		\begin{equation}\label{eq:Kball}
			K_\varphi(t)\leq k\frac{\rho_\varphi(2t)}{t}.
		\end{equation}
		Put $\widetilde{R}_\eta=
		\max\{R_\eta,b_\eta/a\}$ and
		$A=(2k\widetilde{R}_\eta)^{-1}$,
		where \(a=\Psi^{-1}(1)\) and
		\(b_\eta=\Psi^{-1}(\eta/t_0)\).
		Then
		\begin{equation}\label{eq:Ueta}
			U_\eta^{-1}(1/t)=\Psi^{-1}(\eta/t)
			\leq2\Psi^{-1}(\eta/(2t))
			\leq2\widetilde{R}_\eta
			\Psi^{-1}(1/\rho_\varphi(2t)).
		\end{equation}
		Combining \eqref{eq:Kball} and \eqref{eq:Ueta}, we get
		\begin{equation}\label{eq:mixedhyp}
			K_\varphi(t)\leq\frac{1/t}{\Psi(AU_\eta^{-1}(1/t))}.
		\end{equation}
		Let $\|f\|_{U_\eta}\leq1$.
		Applying \cite[Lemma 4.14]{MR2681410} to $f/K_0$ and $E=\overline{\mathbb{D}}$,
		we have \(\int\Psi(A|f|/(8K_0L))d\mu\leq1\),
		where \(L=1+(\pi/2)C_0\geq1\) and \(K_0\), \(C_0\) are
		given in \Cref{lem:uniform-maximal-expanded}.
		Hence
		$\|C_\varphi f\|_\Psi\leq8K_0L/A
		=16K_0Lk\widetilde{R}_\eta$,
		and \(N_\eta
		\leq 16K_0Lk\max\{R_\eta,b_\eta/a\}\),
		which proves \eqref{eq:B2} \(\implies\) \eqref{eq:B1}.

		\eqref{eq:B2}\(\implies\)\eqref{eq:B'}.	
		For each $\varepsilon>0$ choose \(0<\eta_\varepsilon<1\) with
		\(R_{\eta_\varepsilon} \leq \varepsilon\). Then
		$\Psi^{-1}(\eta_\varepsilon/h)\leq\varepsilon \Psi^{-1}(1/\rho_\varphi(h))$ for all $0<h<h_0$. Hence $h\Psi\left(
		\varepsilon\Psi^{-1}(1/\rho_\varphi(h))\right)\geq\eta_\varepsilon$. This proves \eqref{eq:B'}.
		
		\eqref{eq:B'}\(\implies\)\eqref{eq:B2}.
		Fix $\varepsilon>0$. Then \eqref{eq:B'} gives $d>0$ and $0<h_1<h_0$ such that,
		for all $0<h<h_1$,
		$h\Psi\big(\varepsilon\Psi^{-1}(1/\rho_\varphi(h))\big)>d$.
		Let $0<\eta<1$ with $\eta\leq d$. For $0<h<h_1$,
		we have \(\Psi^{-1}(\eta/h) \leq \Psi^{-1}(d/h) \leq \varepsilon \Psi^{-1}\big(1/\rho_\varphi(h)\big).\)
		For $h_1\leq h<h_0$ one has $\Psi^{-1}(1/\rho_\varphi(h))\geq\Psi^{-1}(1)$,
		since $\rho_\varphi(h)\leq1$. Thus
		\[
		R_\eta\leq
		\max\{\varepsilon,\Psi^{-1}(\eta/h_1)/\Psi^{-1}(1)\}.
		\]
		Thus $\limsup_{\eta\downarrow0}R_\eta\leq\varepsilon$ for every $\varepsilon>0$,
		which proves \eqref{eq:B2}.
		
		\eqref{eq:B}\(\iff\)\eqref{eq:B'}.
		Fix $\varepsilon>0$.
		Let $t_1=\psi^{-1}(1)$ and $C=1+t_1$.
		Convexity gives
		\(t\leq t_1\psi(t)\) for all \(t\geq t_1\).
		Then
		\begin{equation}\label{eq:eventual-comparison-expanded}
			\Psi(t)=\psi(t)+t
			\leq(1+t_1)\psi(t)= C\psi(t)
			\qquad(t\geq t_1).
		\end{equation}
		For $u \geq \max\{C,\psi(t_1/\varepsilon)\}$,  convexity and \eqref{eq:eventual-comparison-expanded} imply
		\begin{equation*}
			C^{-1}\psi^{-1}(u)\leq\psi^{-1}(u/C)
			\leq\Psi^{-1}(u)\leq\psi^{-1}(u).
		\end{equation*}
		Consequently, 
		\[
		\psi((\varepsilon/C)\psi^{-1}(u))
		\leq\psi(\varepsilon\Psi^{-1}(u))
		\leq\Psi(\varepsilon\Psi^{-1}(u))
		\leq\Psi(\varepsilon\psi^{-1}(u))
		\leq C\psi(\varepsilon\psi^{-1}(u)).
		\]
		In particular,
		\begin{equation*}
			\psi((\varepsilon/C)\psi^{-1}(u))
			\leq\Psi(\varepsilon\Psi^{-1}(u))
			\leq C\psi(\varepsilon\psi^{-1}(u)),
		\end{equation*}
		which proves \eqref{eq:B}\(\iff\)\eqref{eq:B'}.
	\end{proof}

	\begin{lemma}\label{lem:radialmod}
		Let $f\in H^\Psi$ and $\lambda>0$. If
		$\Psi(|f^*|/\lambda)\in L^1(m)$, then
		\[
		\lim_{r\to1}\int_\mathbb{T}
		\Psi\left(\frac{|f_r^*-f^*|}{2\lambda}\right)dm=0.
		\]
	\end{lemma}
	
	\begin{proof}
		By the Poisson representation, $f_r^*=P_r*f^*$. 
		Let $G=\Psi(|f^*|/\lambda)$ and put
		\[
		H_r=\Psi\left(\frac{|f_r^*-f^*|}{2\lambda}\right),\qquad
		Q_r=\frac{(P_r*G+G)}{2}.
		\]
		Jensen's inequality implies $ H_r\leq Q_r$. Radial convergence gives $H_r\to0$
		almost everywhere, and approximation by the Poisson kernels gives $\|Q_r-G\|_1\to0$.
		Where $H_r>G$, we have $H_r-G\leq Q_r-G$. Thus
		\(
		H_r\leq\min\{H_r,G\}+|Q_r-G|
		\) almost everywhere.
		Lebesgue's dominated convergence 
		theorem applied to the first term and $L^1$ convergence
		applied to the second show that $\int H_r dm\to0$.
	\end{proof}

	\begin{lemma}\label{lem:range}
		If condition \eqref{eq:B1} holds,
		then $C_\varphi(H^\Psi)\subset HM^\Psi$.
	\end{lemma}
	
	\begin{proof}
		Fix $f\in H^\Psi$ and choose $\lambda>0$ with
		$\Psi(|f^*|/\lambda)\in L^1(m)$. 
		For \(0 < r < 1\),
		let
		\[
		\eta_r=\int\Psi\left(\frac{|f^*-f_r^*|}{2\lambda}\right) dm.
		\]
		Then $\|f-f_r\|_{U_{\eta_r}}\leq2\lambda$ and \(\eta_r \to0\) as \(r \to 1\) by \Cref{lem:radialmod}.
		Thus $\|C_\varphi f-C_\varphi f_r\|_\Psi\leq2\lambda N_{\eta_r}$.
		Hence $C_\varphi f_r\to C_\varphi f$ as \(r \to 1\). Since \(C_\varphi(HM^\Psi)\subset HM^\Psi\) and $HM^\Psi$ is closed in \(H^\Psi\), we have $C_\varphi f\in HM^\Psi$.
	\end{proof}

	The lemma below is from
	\cite[Lemma 11]{MR2444526}.
	
	\begin{lemma}\label{lem:c0}
		Let $g_n\in M^\Psi$ and suppose that $\|g_n\|_\Psi=1$ and
		\[
		\int_{\mathbb{T}}\Psi(|g_n|/M) dm\to0
		\]
		for some \(M>0\).
		Then $(g_n)$ has a subsequence equivalent to \((e_n)\).
	\end{lemma}

	\begin{proposition}\label{prop:full}
		If $C_\varphi$ is weakly compact on $H^\Psi$, then
		$C_\varphi(H^\Psi)\subset HM^\Psi$. Conversely, if $C_\varphi$ is compact on $H^2$ and
		$C_\varphi(H^\Psi)\subset HM^\Psi$, then $C_\varphi$ is weakly compact and strictly
		singular on $H^\Psi$.
	\end{proposition}
	
	\begin{proof}
		Suppose $C_\varphi$ is weakly compact, and fix $f\in H^\Psi$.
		Choose an increasing sequence $(r_n)$ in $(0,1)$ with $r_n\to1$.
		Boundedness of $(f_{r_n})$ and weak compactness of $C_\varphi$ imply that $(C_\varphi f_{r_n})$ is relatively weakly compact. Take a weakly convergent subsequence with
		limit $g$. Since
		$C_\varphi f_{r_n}(z)=f(r_n\varphi(z))\to C_\varphi f(z)$, we have $g=C_\varphi f$.
		Each $C_\varphi f_{r_n}\in HM^\Psi$, so $C_\varphi f\in HM^\Psi$.
		
		Conversely, suppose $C_\varphi$ is compact on $H^2$ and
		$C_\varphi(H^\Psi)\subset HM^\Psi$. Then $\mu_\varphi$ is a vanishing
		Carleson measure. If $(v_n)$ is bounded in $H^\Psi$ and converges to zero uniformly on compact subsets of ${\mathbb{D}}$,
		\Cref{lem:modcompact} gives
		\begin{equation}\label{eq:full-modular-notation}
			\int\Psi(|g_n^*|/K) dm\to0
			\quad\text{for some }K>0,
		\end{equation}
		where \(g_n=C_\varphi v_n\in HM^\Psi\).
		We have that
		\begin{equation}\label{eq:full-weak-null-notation}
			C_\varphi v_n\to0\qquad\text{weakly in }H^\Psi.
		\end{equation}
		Suppose that this convergence fails. Then there exist $\sigma\in(H^\Psi)^*$, $\varepsilon>0$ and a subsequence, still denoted by \((g_n)\), such that $|\sigma(g_n)|\geq\varepsilon$ for each \(n\). 
		Let \(d = \varepsilon / \|\sigma\|\) and \(B = \|C_\varphi\| \sup_n \|v_n\|\).
		Then
		$d\leq\|g_n\|_\Psi\leq B$.
		Let \(h_n=g_n/\|g_n\|_\Psi\).
		Then
		\[
		\int\Psi\!\left(\frac{|h_n^*|}{K/d}\right)dm
		\leq\int\Psi(|g_n^*|/K)dm\longrightarrow0.
		\]
		\Cref{lem:c0} gives a subsequence $(h_{n_j})$ and an isomorphism
		$J:c_0\to[h_{n_j}]$ with $Je_j=h_{n_j}$. Thus
		\[
		|\sigma(g_{n_j})|
		=\|g_{n_j}\|_\Psi|\sigma(h_{n_j})|
		\leq B|\sigma(h_{n_j})|\to0,
		\]
		a contradiction.
		Given an arbitrary sequence \((f_n)\) in the unit ball of \(H^\Psi\), take a locally uniformly convergent subsequence \((f_{n_j})\) by Montel’s theorem. Fatou’s lemma puts its limit \(f\) in the unit ball. Apply \eqref{eq:full-weak-null-notation} to  \(f_{n_j}-f\). We have that \((C_\varphi f_{n_j})\) converges weakly to \(C_\varphi f\).

		It remains to prove strict singularity. Suppose $C_\varphi$ is bounded below by $c>0$
		on an infinite-dimensional closed subspace $M$.
		Choose $f_n\in M$ with $\|f_n\|_\Psi=1$ and 
		\[
		\widehat f_n(k)=0\quad(0\leq k<n).
		\]
		The continuous inclusion $H^\Psi\hookrightarrow H^1$ gives
		$C_1>0$ such that
		\[
		|\widehat f_n(k)|\leq\|f_n\|_1\leq C_1\qquad(n\geq1, k\geq0).
		\]
		Hence, for $0<r<1$,
		\[
		\sup_{|z|\leq r}|f_n(z)|\leq\sum_{k=n}^\infty C_1r^k
		=\frac{C_1r^n}{1-r}\to0.
		\]
		\Cref{lem:modcompact} gives \(K>0\) with \(\int\Psi(|(C_\varphi f_n)^*|/K)dm\to0\). Then
		\[\int\Psi\!\left(
		\frac{|(C_\varphi f_n)^*|/\|C_\varphi f_n\|_\Psi}{K/c}\right)dm
		\leq\int\Psi(|(C_\varphi f_n)^*|/K)dm\to0.\]
		\Cref{lem:c0} gives a subsequence
		$h_j=C_\varphi f_{n_j}/\|C_\varphi f_{n_j}\|_\Psi$
		and constants $a,b>0$ such that, for all $\alpha\in c_{00}$,
		\[
		a\|\alpha\|_\infty\leq\left\|\sum_j\alpha_jh_j\right\|_\Psi
		\leq b\|\alpha\|_\infty.
		\]
		Put $u_j=f_{n_j}/\|C_\varphi f_{n_j}\|_\Psi$. Then
		\[
		\frac a{\|C_\varphi\|}\|\alpha\|_\infty
		\leq\left\|\sum_j\alpha_ju_j\right\|_\Psi
		\leq\frac bc\|\alpha\|_\infty\qquad(\alpha\in c_{00}).
		\]
		Thus $e_j\mapsto u_j$ extends to an isomorphism $J:c_0\to[u_j]$,
		and $C_\varphi J$ is bounded below, which contradicts \cite[Theorem 2.4.10]{MR3526021}
	\end{proof}
	
	We prove the contrapositive by constructing an infinite-dimensional
	subspace on which the operator is bounded below.
	
	\begin{proposition}\label{prop:Anecessary}
		If $C_\varphi$ is strictly singular on $H^\Psi$,
		then condition \eqref{eq:A} holds.
	\end{proposition}
	
	\begin{proof}
		Assume that condition \eqref{eq:A} fails. Then there are \(c>0\) and sequences \((h_j)\subset (0,1)\) and \((\xi_j)\subset \mathbb{T}\) such that \(h_j\to 0\) as \(j\to\infty\) and 
		\begin{equation}\label{eq:nec-mass}
			\mu(S(\xi_j,h_j))\geq ch_j.
		\end{equation}
		By compactness of \(\mathbb{T}\), we choose a subsequence of \((\xi_j)\), still denoted by \((\xi_j)\), so that \(\xi_j\to \xi\in \mathbb{T}\).
		Put $u_j=u_{\xi_j,h_j}$, $A_j=\Psi^{-1}(1/h_j)$ and $f_j=A_ju_j$, where
		$u_{\xi,h}$ is defined in \eqref{eq:u_xi_h}.
		Then
		\begin{equation}\label{eq:peakmod}
			\int_\mathbb{T}\Psi(t|f_j|)dm
			=\int_\mathbb{T}\Psi(tA_j|u_j|)dm
			\leq\Psi(tA_j)\int_\mathbb{T}|u_j|dm
			\leq h_j\Psi(tA_j)\qquad(t\geq0)
		\end{equation}
		and
		\begin{equation}\label{eq:nec-peak-size}
			|f_j|\leq A_j,
			\quad\Psi(A_j)=1/h_j,\quad A_j\leq1/h_j.
		\end{equation}
		For $s>0$ define
		\[
		U_s=\{\zeta \in \mathbb{T}:|\zeta-\xi|<s\},\qquad
		V_s=\{\zeta \in \mathbb{T}:|\varphi^*(\zeta)-\xi|<s\}.
		\]
		Then
		\[
		m\left(\bigcap_{s>0}U_s\right)=m\{\xi\}=0,\qquad
		m\left(\bigcap_{s>0}V_s\right)=m\{\zeta \in \mathbb{T}:\varphi^*(\zeta)=\xi\}=0;
		\]
		hence
		\begin{equation}\label{eq:nec-shrinking-sets}
			m(U_s)\to0,\qquad m(V_s)\to0\qquad(s\to0).
		\end{equation}
		For fixed $j$, we have
		\begin{equation}\label{eq:nec-inner-tail}
			\|f_j\chi_{U_s}\|_\Psi\to0,\qquad
			\|C_\varphi f_j\chi_{V_s}\|_\Psi\to0\qquad(s\to0).
		\end{equation}
		For fixed $s>0$, take $j$ so large that $|\xi_j-\xi|+h_j\leq s/2$.
		If $|z|\leq1$ and $|z-\xi|\geq s$, then
		$|1-(1-h_j)\overline{\xi_j}z|\geq s/2$.
		Thus
		\begin{equation}\label{eq:nec-outer-sup}
			\max\left\{\sup_{\mathbb{T}-U_s}|f_j|,
			\sup_{\mathbb{T}-V_s}|C_\varphi f_j|\right\}
			\leq4A_jh_j^2/s^2\leq4h_j/s^2\to0.
		\end{equation}
		Therefore
		\begin{equation}\label{eq:nec-outer-tail}
			\|f_j\chi_{U_s^c}\|_\Psi\to0,\qquad
			\|C_\varphi f_j\chi_{V_s^c}\|_\Psi\to0\qquad(j\to\infty).
		\end{equation}
		
		Set $d=\min\{c/2,1\}$ and choose $\delta_n>0$ with
		$D=\sum_n\delta_n<d/32$. We select $j_n$ and $s_n$ recursively.
		Start with $s_1=3$ and any initial index $j_1$. Then
		$U_{s_1}=V_{s_1}=\mathbb T$. Once $j_n,s_n$ have been chosen, choose
		$s_{n+1}<s_n/2$ so that 
		\[	\|f_{j_n}\chi_{U_{s_{n+1}}}\|_\Psi<\delta_n, \quad
		\|C_\varphi f_{j_n}\chi_{V_{s_{n+1}}}\|_\Psi<\delta_n, \quad
		m(V_{s_{n+1}})<ch_{j_n}/2.\]
		Then choose $j_{n+1}>j_n$ so that 
		\begin{equation*}
			|\xi_{j_{n+1}}-\xi|+h_{j_{n+1}}<s_{n+1}/2,\quad
			\|f_{j_{n+1}}\chi_{U_{s_{n+1}}^c}\|_\Psi<\delta_{n+1},\quad
			\|C_\varphi f_{j_{n+1}}\chi_{V_{s_{n+1}}^c}\|_\Psi<\delta_{n+1}.
		\end{equation*}
		Relabel the selected terms as $f_n$, $h_n$, $\xi_n$ and $A_n$, and put
		\[
		g_n=f_n\chi_{U_{s_n}\setminus U_{s_{n+1}}},\qquad
		v_n=C_\varphi f_n\chi_{V_{s_n}\setminus V_{s_{n+1}}}.
		\]
		Then
		\begin{equation}\label{eq:nec-perturbation}
			\|f_n-g_n\|_\Psi<2\delta_n,\qquad
			\|C_\varphi f_n-v_n\|_\Psi<2\delta_n.
		\end{equation}
		The inclusion $S(\xi_n,h_n)\subset S(\xi,s_n)$ holds for every
		$n$. Put
		\[
		E_n=(\varphi^*)^{-1}(S(\xi_n,h_n))\setminus V_{s_{n+1}}.
		\] 
		Then
		\(E_n\subset V_{s_n}\setminus V_{s_{n+1}}\) and $m(E_n)\geq ch_n/2\geq dh_n$, while $|v_n|\geq A_n/4$ on $E_n$.
		
		For $b\in c_{00}$ define
		\[
		L(b)=\inf\left\{\lambda>0:
		\sum_nh_n\Psi(|b_n|A_n/\lambda)\leq1\right\}.
		\]
		If \(\sum_nh_n\Psi(|b_n|A_n/\lambda)\leq1\), then
		\[
		h_n\Psi(|b_n|A_n/\lambda)\leq1=h_n\Psi(A_n)
		\Longrightarrow |b_n|A_n/\lambda\leq A_n
		\Longrightarrow |b_n|\leq\lambda.
		\]
		Taking the infimum gives
		\begin{equation}\label{eq:nec-L-lower}
			\|b\|_\infty\leq L(b).
		\end{equation}
		Disjointness and \eqref{eq:peakmod} give, 
		for every $\lambda>0$,
		\[
		\begin{aligned}
			\int\Psi\left(\frac{|\sum_nb_ng_n|}{\lambda}\right)dm
			&=\sum_n\int_{U_{s_n}\setminus U_{s_{n+1}}}
			\Psi(|b_n||f_n|/\lambda)dm\\
			&\leq\sum_nh_n\Psi(|b_n|A_n/\lambda).
		\end{aligned}
		\]
		Hence
		\begin{equation}\label{eq:nec-source-L}
			\left\|\sum_nb_ng_n\right\|_\Psi\leq L(b).
		\end{equation}
		We also have
		\begin{equation}\label{eq:nec-image-modular}
			\begin{aligned}
				\int\Psi\left(\frac{|\sum_nb_nv_n|}{\lambda}\right)dm
				&\geq\sum_n\int_{E_n}\Psi(|b_n||v_n|/\lambda)dm\\
				&\geq d\sum_nh_n\Psi(|b_n|A_n/(4\lambda)).
			\end{aligned}
		\end{equation}
		If $\lambda>\|\sum_nb_nv_n\|_\Psi$, the left side in \eqref{eq:nec-image-modular} is at most one.
		Since $0<d\leq1$,
		\[
		\Psi(dt)\leq d\Psi(t)
		\Longrightarrow
		\sum_nh_n\Psi\left(\frac{d|b_n|A_n}{4\lambda}\right)\leq1
		\Longrightarrow L(b)\leq4\lambda/d.
		\]
		Letting $\lambda\to\|\sum_nb_nv_n\|_\Psi$ yields
		\begin{equation}\label{eq:nec-image-L}
			\left\|\sum_nb_nv_n\right\|_\Psi\geq(d/4)L(b).
		\end{equation}
		For every $b\in c_{00}$, \eqref{eq:nec-perturbation} implies
		\[
		\begin{aligned}
			\left\|\sum_nb_n(f_n-g_n)\right\|_\Psi
			&\leq2\sum_n|b_n|\delta_n\leq2D\|b\|_\infty,\\
			\left\|\sum_nb_n(C_\varphi f_n-v_n)\right\|_\Psi
			&\leq2\sum_n|b_n|\delta_n\leq2D\|b\|_\infty.
		\end{aligned}
		\]
		Combining \eqref{eq:nec-L-lower}--\eqref{eq:nec-image-L},
		\[
		\begin{aligned}
			\left\|\sum_nb_nf_n\right\|_\Psi&\leq(1+2D)L(b),\\
			\left\|C_\varphi \sum_nb_nf_n\right\|_\Psi&\geq(d/4-2D)L(b)\\
			&\geq\frac{d/4-2D}{1+2D}
			\left\|\sum_nb_nf_n\right\|_\Psi.
		\end{aligned}
		\]
		Therefore \(C_\varphi\) is bounded below on \(\operatorname{span}\{f_n\}\), so it is not strictly singular.
	\end{proof}

	\begin{proposition}\label{prop:Bnecessary}
		If condition \eqref{eq:B'} fails, then 
		$C_\varphi$ fixes a copy of \(c_0\) on $H^\Psi$.
	\end{proposition}
	\begin{proof}
		If condition \eqref{eq:B'} fails, choose $\varepsilon>0$ and a sequence \((h_n)\subset (0,1)\) such that \(h_n\to 0\) as \(n\to\infty\), 
		$\rho_\varphi(h_n)>0$ for each \(n\) and 
		$h_n\Psi(\varepsilon y_n)\to0$, where
		$y_n=\Psi^{-1}(1/\rho_\varphi(h_n))$.
		Choose $\xi_n \in \mathbb{T}$ with
		$\mu(S(\xi_n,h_n))\geq\rho_\varphi(h_n)/2$ and put
		$g_n=\varepsilon y_nu_{\xi_n,h_n}$.
		Then $g_n\in H^\infty$ and
		$\int\Psi(|g_n|) dm\leq h_n\Psi(\varepsilon y_n)\to0$.
		For every $0<\lambda<\varepsilon/8$, we have
		\[
		\int\Psi(|C_\varphi g_n|/\lambda) dm
		\geq\tfrac12\rho_\varphi(h_n)
		\Psi(\varepsilon y_n/(4\lambda))
		>\rho_\varphi(h_n)\Psi(y_n)=1.
		\]
		Thus
		\begin{equation}\label{eq:nec-B-image-lower}
			\|C_\varphi g_n\|_\Psi\geq\varepsilon/8,
		\end{equation}
		so $a :=\varepsilon/(8\|C_\varphi\|)\leq\|g_n\|_\Psi$.
		For all sufficiently large $n$, we have \(\int\Psi(|g_n|)dm\leq1\), so \(\|g_n\|_\Psi\leq1\).
		Discard the finitely many preceding terms, and put $q_n=g_n/\|g_n\|_\Psi \in HM^\Psi$.
		Then
		\[
		\int\Psi(a|q_n|)dm
		=\int\Psi\left(\frac{a|g_n|}{\|g_n\|_\Psi}\right)dm
		\leq\int\Psi(|g_n|)dm\longrightarrow0.
		\]
		\Cref{lem:c0} gives a subsequence of \((q_n)\), still denoted by \((q_n)\), and an isomorphism \(J\colon c_0\to [q_n]\) such that \(Je_n = q_n\) and \(\|C_\varphi Je_n\|_\Psi
		=\frac{\|C_\varphi g_n\|_\Psi}{\|g_n\|_\Psi}\geq\varepsilon/8\) for each \(n\).
		\Cref{lem:c0image}, applied to $C_\varphi J$, gives a subsequence $(e_{n_j})$ and
		$c>0$ such that
		\(
		\left\|C_\varphi J\sum_jb_je_{n_j}\right\|_\Psi\geq c\|b\|_\infty
		\) 
		for all \(b\in c_{00}\).
		Set $E=[e_{n_j}] \subset c_0$. Then \(\|C_\varphi(Jx)\|_\Psi\geq c\|x\|_\infty
		\geq\frac c{\|J\|}\|Jx\|_\Psi\) for any \(x \in E\).
		Define \(I_E:c_0\longrightarrow E\) by
		\[
		(I_Eb)_n=\begin{cases}b_j,&n=n_j,\\0,&n\notin\{n_j:j\geq1\}.\end{cases}
		\]
		Then
		\(I_Ee_j=e_{n_j}\), \(\|I_Eb\|_\infty=\|b\|_\infty\) and \(I_E(c_0)=E\).
		Hence $J_0=JI_E:c_0\to J(E)$ is an isomorphism, and for any \(b\in c_0\), 
		\[
		\|C_\varphi J_0 b\|_\Psi = \|C_\varphi J I_E b\|_\Psi \ge \frac{c}{\|J\|} \|J I_E b\|_\Psi = \frac{c}{\|J\|} \|J_0 b\|_\Psi.
		\]
		Thus $C_\varphi$ fixes a copy of \(c_0\) on $H^\Psi$.
	\end{proof}

	\Cref{thm:operator-classification} follows from   \Cref{prop:regularization-expanded}, \Cref{prop:comparison} and  the theorem below.
	
	\begin{theorem}\label{thm:operator-classification_Psi}
		The following statements are equivalent:
		\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,nosep]
			\item \label{item:a} $C_\varphi$ is strictly singular on $H^\Psi$.
			\item \label{item:b} Conditions \eqref{eq:A} and \eqref{eq:B'} both hold.
			\item \label{item:c} $C_\varphi$ is compact on $H^2$ and
			$C_\varphi(H^\Psi)\subset HM^\Psi$.
			\item \label{item:d} $C_\varphi$ is compact on $H^2$ and weakly compact on $H^\Psi$.
		\end{enumerate}
	\end{theorem}
	
	\begin{proof}
		\Cref{prop:Anecessary,prop:Bnecessary} imply \ref{item:a} \(\implies
		\) \ref{item:b}.
		Condition \eqref{eq:B'} implies $C_\varphi(H^\Psi)\subset HM^\Psi$ by \Cref{prop:comparison} and \Cref{lem:range}, so \ref{item:b} \(\implies\) \ref{item:c}.
		\Cref{prop:full} gives \ref{item:c} \(\implies\) \ref{item:a}, 
		\ref{item:c} \(\implies\) \ref{item:d}
		and \ref{item:d} \(\implies\) \ref{item:c}.
	\end{proof}

	\begin{proof}[Proof of \Cref{cor:delta}]
		Suppose $\psi\in\Delta_2$. 
		Then the strict singularity and compactness of \(C_\varphi\) on \(H^\psi\) are equivalent by
		\Cref{prop:delta02} and \Cref{thm:growth-classification}.
		Choose \(K>1\) and \(x_0>0\) such that \(\psi(2x)\le K\psi(x)\) for \(x\ge x_0\). Fix \(\varepsilon>0\) and choose \(j_\varepsilon\in \mathbb{N}\) with \(2^{-j_\varepsilon}\le \varepsilon\). Then \(\psi(x)\le K^{j_\varepsilon}\psi(2^{-j_\varepsilon}x)\le K^{j_\varepsilon}\psi(\varepsilon x)\) for \(x\ge 2^{j_\varepsilon}x_0\). Choose \(C>0\) with \(\rho_\varphi(h)\le C h\) for \(0<h<1\). We can choose \(\delta>0\) such that
		\(
		y_h:=\psi^{-1}\big(1/\rho_\varphi(h)\big)>2^{j_\varepsilon}x_0
		\)
		for \(0<h<\delta\), since \(y_h\to\infty\). Thus, for \(0<h<\delta\),
		\[
		h\psi(\varepsilon y_h)\ge K^{-j_\varepsilon} h\psi(y_h)=\frac{h}{K^{j_\varepsilon}\rho_\varphi(h)}\ge \frac{1}{K^{j_\varepsilon} C}>0,
		\]
		hence \eqref{eq:B} holds. Thus, \(C_\varphi\) is compact on \(H^2\) if and only if \(C_\varphi\) is strictly singular on \(H^\psi\) by \Cref{thm:operator-classification}.
		
		Suppose $\psi\notin\Delta_2$.
		Then \eqref{eq:B} implies \eqref{eq:A}.
		Assume \eqref{eq:A} fails.
		Then
		\[
		L:=\limsup_{h\to 0} \rho_\varphi(h)/h >0.
		\]
		\Cref{lem:Theorem4.19} gives some \(h_0>0\) and \(k\ge 1\) such that
		\(\rho_\varphi(s)/s\le k \rho_\varphi(h)/h\) for \(0<s<h<h_0\). Letting \(s\to 0\)
		shows \(\rho_\varphi(h)/h\ge L/k\).
		For sufficiently large $x$, put $h=1/\psi(x)<h_0$ and $D=\max\{1,k/L\}$.
		Then \(\rho_\varphi(h) \ge L/\big(k\psi(x)\big)\) and
		$y_h=\psi^{-1}(1/\rho_\varphi(h))\leq Dx$ by convexity.
		Condition \eqref{eq:B} at $\varepsilon=1/(2D)$ gives, for some $d>0$ and sufficiently large \(x\),
		\[
		d\psi(x)\leq\psi(\varepsilon y_h)\leq\psi(x/2).
		\]
		Hence \(\psi(2x)\leq d^{-1}\psi(x)\) for sufficiently
		large \(x\) and therefore $\psi\in\Delta_2$,
		a contradiction.
		By
		\Cref{thm:operator-classification}, \eqref{eq:B} is then equivalent to
		strict singularity and implies weak compactness. If $C_\varphi$ is weakly compact on \(H^\psi\), then
		\eqref{eq:B} holds by \Cref{prop:Bnecessary} and
		\cite[Theorem 2.4.10]{MR3526021}.
	\end{proof}

	\section{Proof of \texorpdfstring{\Cref{thm:growth-classification}}{Theorem \getrefnumber{thm:growth-classification}}}\label{sec:growth-proof}

	Throughout this section, \(\psi\) denotes an Orlicz function.
	By \Cref{prop:equivalence}, we may assume $\psi\geq{\mathrm{id}}$, since $\psi\sim\psi+\mathrm{id}$.
	Then $\psi$ is strictly increasing.
	For $b,d>1$, $0<\varepsilon<1$ and $x\geq1$, put
	\[
	G_{b,d,\varepsilon}(x)=
	\sup\left\{\frac{\psi(dy)}{\psi(y)}:1\leq y\leq x,\
	\frac{\psi(y/b)}{\psi(y)}\leq\varepsilon\right\}.
	\]
	Hence
	\[
		0<\varepsilon\leq\varepsilon'<1
		\Longrightarrow G_{b,d,\varepsilon}(x)
		\leq G_{b,d,\varepsilon'}(x).
	\]

	\begin{lemma}\label{lem:failure}
		Condition \ref{cond:C} 
		fails if and only if there are $a>1$ and
		a sequence \((x_n)\)  with $x_n\to\infty$ and $ M_n:={\psi(ax_n)}/{\psi(x_n)}\to\infty$, such that
		for every $b,d>1$,
		\begin{equation}\label{eq:failure-envelope}
			\lim_{0 < \varepsilon < 1}\limsup_{n\to\infty}
			\frac{G_{b,d,\varepsilon}(x_n)}{M_n}=0.
		\end{equation}
		Moreover, 
		\begin{equation}\label{eq:past-positive}
			\liminf_{n\to\infty}\frac{\psi(x_n/b)}{\psi(x_n)}>0.
		\end{equation}
	\end{lemma}
	
	\begin{proof}
		Suppose $\psi$ satisfies condition \ref{cond:C} and put
		\[H(\varepsilon) = \limsup_{n\to\infty}
		\frac{G_{b,d,\varepsilon}(x_n)}{\psi(ax_n)/\psi(x_n)}.\]
		Fix $0<\varepsilon<1$.
		Since ${\psi(y_k/b)}/{\psi(y_k)} \to 0$,  there exists $K_\varepsilon$ such that ${\psi(y_k/b)}/{\psi(y_k)} \le \varepsilon$ whenever $k \ge K_\varepsilon$.
		Then
		\[
		\frac{G_{b,d,\varepsilon}(x_{n_k})}{\psi(a{x_{n_k}})/\psi(x_{n_k})}
		\ge
		\frac{\psi(d{y_k})/\psi(y_k)}{\psi(a{x_{n_k}})/\psi(x_{n_k})}
		\ge c.
		\]
		Thus
		\[
		H(\varepsilon) \ge \limsup_{k\to\infty}
		\frac{G_{b,d,\varepsilon}(x_{n_k})}{\psi(a{x_{n_k}})/\psi(x_{n_k})}
		\ge c.
		\]
		So
		\[\inf_{0 < \varepsilon < 1}\limsup_{n\to\infty}
		\frac{G_{b,d,\varepsilon}(x_n)}{\psi(ax_n)/\psi(x_n)} \geq c > 0.\]
		
		Conversely, choose $0 < c < \inf_{0 < \varepsilon < 1}H(\varepsilon)$.
		Let $\varepsilon_k=(k+1)^{-1}$ and choose $n_k>n_{k-1}$
		with 
		$$G_{b,d,\varepsilon_k}(x_{n_k})>c \frac{\psi(a{x_{n_k}})}{\psi(x_{n_k})}.$$
		Then there exists $y_k \le x_{n_k}$ with
		${\psi(y_k/b)}/{\psi(y_k)}\leq\varepsilon_k$ and ${\psi(dy_k)}/{\psi(y_k)} > c{\psi(ax_{n_k})}/{\psi(x_{n_k})}$.
		Fix $M>0$. Since $\sup_{y\le M}{\psi(dy)}/{\psi(y)}<\infty$, there is $K_M$ such that
		\[
		k\ge K_M \implies \frac{\psi(dy_k)}{\psi(y_k)}>\sup_{y\le M}\frac{\psi(dy)}{\psi(y)} \implies y_k\ge M.
		\]
		We have $y_k\to\infty$.
		
		If \eqref{eq:past-positive} fails, choose \((n_k)\) such that \(n_k > n_{k-1}\) and
		\(
		{\psi(x_{n_k}/b)}/{\psi(x_{n_k})} \le k^{-1}.
		\)
		Let \(y_k = x_{n_k}\), \(d = a\) and \(c = 1\). Then condition \ref{cond:C} holds.
	\end{proof}

	The following proposition gives a sequential formulation of \eqref{eq:B} used
	in the proof of \Cref{thm:growth-classification}.

	\begin{proposition}
		\label{prop:bridge}
		Let $\psi$ be an Orlicz function
		and let $\varphi$ be an analytic self-map of $\mathbb D$. Then condition \eqref{eq:B} fails
		if and only if there exist
		$a,b>1$, $\delta>0$ and \((x_n)\) with $x_n\to\infty$ and \({\psi(x_n/b)}/{\psi(x_n)}\to0\) as \(n \to \infty\) such that
		\begin{equation}\label{eq:OW}
			\rho_\varphi\left(\frac1{\psi(x_n)}\right)
			\psi(ax_n)\geq\delta\qquad(n\in \mathbb{N}).
		\end{equation}
	\end{proposition}

	\begin{proof}
		By \Cref{prop:comparison}, we may assume that $\psi$ is strictly increasing.
		Suppose condition \eqref{eq:B} fails. Choose $\varepsilon>0$
		and \((h_n)\) such that $h_n\to0$ and \(h_n\psi(\varepsilon y_n)\to0\), where
		\(
		y_n=\psi^{-1}(1/\rho_\varphi(h_n)).
		\)
		Put $x_n=\psi^{-1}(1/h_n)$. 
		The Carleson bound gives
		$C\geq1$ with $\rho_\varphi(h_n)\leq Ch_n$ after discarding
		finitely many terms.
		Therefore
		\(
		\psi(x_n)\leq C\psi(y_n)\leq\psi(Cy_n),
		\)
		so \(x_n\leq Cy_n.\)
		Eventually $h_n\psi(\varepsilon y_n)<1$,
		so
		$\varepsilon y_n<x_n$. Let
		$a>\max\{1,\varepsilon^{-1}\}$ and
		$b>\max\{1,C/\varepsilon\}$. Then
		$x_n/b\leq\varepsilon y_n$ and $ax_n\geq y_n$. Hence
		\[
		\frac{\psi(x_n/b)}{\psi(x_n)}\leq h_n\psi(\varepsilon y_n)\to0,
		\]
		\[
		\rho_\varphi(h_n)\psi(ax_n)
		\geq\rho_\varphi(h_n)\psi(y_n)=1.
		\]
		
		Conversely, set
		$h_n=1/\psi(x_n)$, 
		$y_n=\psi^{-1}(1/\rho_\varphi(h_n))$ and $\lambda=\max\{1,\delta^{-1}\}$. Then
		\[
		\psi(y_n)=\frac1{\rho_\varphi(h_n)}
		\leq\delta^{-1}\psi(ax_n)
		\leq\psi(\lambda ax_n).
		\]
		Hence \(y_n\leq\lambda ax_n.\)
		Take $\varepsilon=(\lambda ab)^{-1}$. Then
		\[
		0\leq h_n\psi(\varepsilon y_n)
		\leq\frac{\psi(x_n/b)}{\psi(x_n)}\to0,
		\]
		so \eqref{eq:B} fails.
	\end{proof}

	\begin{proof}[Proof of \Cref{thm:growth-classification}]
		Assume \(\psi\) satisfies condition \ref{cond:C}, and let $C_\varphi$ be strictly singular on $H^\psi$.
		\Cref{thm:operator-classification} implies
		$\rho_\varphi(h)/h\to0$ as \(h \to 0\).
		Set
		\(
		u(x)=\psi(x)\rho_\varphi(1/\psi(x)).
		\)
		Then $u(x)\to0$ as $x\to\infty$.
		\Cref{lem:same-scale} gives $c\geq1$ and $x_0>0$ such that
		\begin{equation}\label{eq:udecrease}
			u(y)\geq c^{-1}u(x)\qquad(x\geq y\geq x_0).
		\end{equation}
		
		To obtain a contradiction, suppose that $C_\varphi$ is noncompact on \(H^\psi\).
		By \cite[Theorem 4.18]{MR2681410}, there exist
		$A_0,\delta>0$ and a sequence \((s_n)\) with $s_n\to0$
		for which
		\[
		\rho_\varphi(s_n)\psi(A_0\psi^{-1}(1/s_n))\geq\delta \qquad (n \in \mathbb{N}).
		\]
		Choose $A>\max\{1,A_0\}$ and put
		$x_n=\psi^{-1}(1/s_n)$. Then
		\begin{equation}\label{eq:noncompactwitness}
			u(x_n)\frac{\psi(Ax_n)}{\psi(x_n)}= \rho_\varphi(s_n)\psi(A\psi^{-1}(1/s_n)) \geq\delta.
		\end{equation}
		Since $u(x_n)\to0$, we have ${\psi(Ax_n)}/{\psi(x_n)}\to\infty$.
		Condition \ref{cond:C} gives $B,D>1$, $C>0$, a subsequence \((x_{n_j})\) and \((y_j)\)
		with $y_j\to\infty$, ${\psi(y_j/B)}/{\psi(y_j)}\to0$, $y_j\leq x_{n_j}$
		and ${\psi(Dy_j)}/{\psi(y_j)}\geq C {\psi(Ax_{n_j})}/{\psi(x_{n_j})}$.
		For all sufficiently large $j$, \eqref{eq:udecrease} and
		\eqref{eq:noncompactwitness} imply
		\[
		\rho_\varphi(1/\psi(y_j))\psi(Dy_j)
		=u(y_j)\frac{\psi(Dy_j)}{\psi(y_j)}\geq
		\frac{C}{c}  u(x_{n_j}) \frac{\psi(A x_{n_j})}{\psi(x_{n_j})}
		\geq  C\delta/c.
		\]
		By \Cref{prop:bridge}, condition \eqref{eq:B} fails, contradicting
		\Cref{thm:operator-classification}. Thus $C_\varphi$ is compact on \(H^\psi\).
		
		Suppose condition \ref{cond:C} fails. Then \Cref{lem:failure} gives $A>1$
		and a  sequence \((x_n)\) with $x_n\to\infty$ and
		$M_n={\psi(Ax_n)}/{\psi(x_n)}\to\infty$
		such that
		\begin{align}
			&\liminf_{n\to\infty}\frac{\psi(x_n/B)}{\psi(x_n)}>0\label{eq:badG}\\
			&\inf_{0<\varepsilon<1}\limsup_{n\to\infty}
			\frac{G_{B,D,\varepsilon}(x_n)}{M_n}=0 \label{eq:inf0}
		\end{align}
		for every \(B,D>1\).
		Let $h_n=1/\psi(x_n)$.
		Since $M_n\to\infty$ and $h_n \to 0$,
		we choose a subsequence of \((x_n)\), still denoted by \((x_n)\),
		such that \(h_1\leq 1/16\), \(h_{n+1}\leq h_n/8\) and \(M_{n+1} > M_n\).
		Put $h_0=1/2$, $M_0=0$, and let
		$b_n=(h_n-h_{n+1})/16$, $L_n=M_{n+1}-M_n$ and $t_n=b_n/L_n$.
		Then
		\begin{equation}\label{eq:realization-b-comparison}
			\frac{7h_n}{128}\leq b_n\leq\frac{h_n}{16},\quad
			b_{n+1}\leq \frac{b_n}{7},\quad
			\sum_{k\geq n}b_k=h_n/16,\quad \sum_{k<n}L_k=M_n,\quad
			\sum b_n=\frac{1}{32}.
		\end{equation}

		We next construct an analytic self-map \(\varphi\)
		so that $C_\varphi$ is strictly singular but noncompact
		on $H^\psi$.

		\begin{lemma}\label{lem:realization}
			Let
			\begin{equation}\label{eq:realization-symbol}
				\varphi(z)=\exp\left[
				-\sum_{n=0}^{\infty}
				\frac{b_n(1-z)}{(1+t_n)+(t_n-1)z}\right].
			\end{equation}
			Then condition \eqref{eq:A} holds, and \(\rho_\varphi(h_n)\ge c{h_n}/{M_n}\) for each \(n\), where $c=1/(4\pi)$.
		\end{lemma}

		\begin{proof}
			For \(w \in \mathbb{H}=\{w:\operatorname{Re} w>0\}\) and \(t \geq 0\), we have $|w/(w+t)|\leq1$. 
			Let
			\[
			F(w)=\sum_{n=0}^{\infty}\frac{b_nw}{w+t_n}, \qquad w \in \mathbb{H}.
			\]
			Then \(|F(w)|\leq1/32\) and \(\varphi(z)=\exp\left[-F((1-z)/(1+z))\right]\).
			For each \(w \in \mathbb{H}\), we have
			\[\operatorname{Re} F(w)=\sum_{n=0}^{\infty}
			\frac{b_n(|w|^2+t_n \operatorname{Re}w)}{|w+t_n|^2}>0.\]
			Thus $\varphi({\mathbb{D}})\subset{\mathbb{D}}$.

			For \(s \in \mathbb{R}\),
			put
			\[
			U(s):=\operatorname{Re} F(is)=\sum_{n=0}^{\infty}\frac{b_ns^2}{t_n^2+s^2},\qquad
			V(s):=\operatorname{Im} F(is)=\sum_{n=0}^{\infty}\frac{b_nt_ns}{t_n^2+s^2}.
			\]
			Then
			$U$ is even, strictly increasing on $[0,\infty)$, and \(U([0,\infty))=[0,1/32)\). Also, \(V\) is odd,
			\(V(0)=0\), \(V(\mathbb{R})\subset[-1/64,1/64]\) and 
			\(V(s)\to0\) as \(|s|\to\infty\).
			In particular, $V(s)>0$ for $s>0$ but is not monotone on that half-line.
			Let
			$z(s)=(1-is)/(1+is)$. Then $\varphi(z(s))=e^{-U(s)}e^{-iV(s)}$.
			
			Fix $0<h<b_0/32$ and put $j=j(h):=\min\{n\in \mathbb{N}:b_n<32h\}$. 
			Then \(b_j<32h\) and \(b_n\geq32h\) for each \(n<j\).
			Fix \(\xi = e^{i\theta} \in \mathbb{T}\).
			If $\varphi(z(s))\in S(\xi,h)$, then
			$U(s)<-\log(1-h)\leq2h$ and \(V(s)\in\cup_{k\in\mathbb Z}I_k\), where
			\(I_k=[-\theta+2\pi k-\gamma,
			-\theta+2\pi k+\gamma]\) and $\gamma=\arcsin h$.
			Define
			\(
			A_h=\{s\in\mathbb R:U(s)\le2h\}.
			\)
			Since $U$ is even and strictly increasing on $[0,\infty)$,
			$A_h$ is a symmetric interval.
			Let $K:=[-1/64,1/64]$. Then
			\[
			\#\{k\in\mathbb Z:I_k\cap K\ne\varnothing\}\le1,
			\]
			since \(|K|=1/{32}\)
			and \(\operatorname{dist}(I_k,I_{k+1})
			=2\pi-2\gamma>2\pi-4h>1/{32}\).
			If \(I_k\cap K = \varnothing\) for every \(k\), then 
			\(\{\zeta:\varphi(\zeta)\in S(\xi,h)\} = \varnothing\).
			Otherwise there is an
			interval $I:=I_{k_0}$ such that \(I\cap K\ne\varnothing\) and
			\begin{equation*}\label{eq:realization-window-containment}
				\{s:\varphi(z(s))\in S(\xi,h)\}
				\subset\{s\in A_h:V(s)\in I\}.
			\end{equation*}
			
			Decompose $V=V_{<j}+V_{\geq j}$, where
			\[
			V_{<j}(s)=\sum_{n<j}\frac{b_nt_ns}{t_n^2+s^2},\qquad
			V_{\ge j}(s)=\sum_{n\ge j}\frac{b_nt_ns}{t_n^2+s^2}.
			\]
			For $s\in A_h$ and $n<j$, 
			\[\frac{b_ns^2}{t_n^2+s^2}\le2h,\]
			so
			$s^2/(t_n^2+s^2)\leq1/16$ and $(s/t_n)^2\leq1/15$.
			Differentiation gives
			\begin{equation}\label{eq:realization-old-derivative}
				V_{<j}'(s)=\sum_{n<j}L_n
				\frac{1-(s/t_n)^2}{(1+(s/t_n)^2)^2}
				\geq\frac{210}{256}{M_j}>0\qquad(s\in A_h).
			\end{equation}
			Put
			$B_j=\sum_{n\geq j}b_n$. We have
			\[
			|V_{\ge j}(s)|
			\le\sum_{n\ge j}\frac{b_nt_n|s|}{t_n^2+s^2}
			\le\frac12\sum_{n\ge j}b_n=\frac{B_j}{2}
			\qquad(s\in\mathbb R).
			\]
			Define
			\[
			J=I+[-B_j/2,B_j/2]
			:=\{x+y:x\in I, |y|\le B_j/2\},
			\]
			and put
			$E=\{s\in A_h:V_{<j}(s)\in J\}$.
			Then \(\{s\in A_h:V(s)\in I\}\subset E\).
			Since $V_{<j}$ is increasing on $A_h$, $E$ is an interval.
			For $s_1<s_2$ in $E$,
			\[
			\frac{210}{256}M_j(s_2-s_1)
			\le V_{<j}(s_2)-V_{<j}(s_1)
			\le |J|\le4h+B_j.
			\]
			Then
			\begin{equation*}\label{eq:realization-inverse-length}
				|E|\leq\frac{256}{210}\frac{4h+B_j}{{M_j}}.
			\end{equation*}
			By \eqref{eq:realization-b-comparison},
			$B_j\leq(7/6)b_j<(112/3)h$.
			Hence
			\[
			m\{\zeta:\varphi(\zeta)\in S(\xi,h)\}
			\leq |E|/\pi
			<\frac{31744}{630\pi}\frac h{M_j}.
			\]
			Taking the supremum over
			\(\xi\in\mathbb{T}\)
			and letting \(h \to 0\)
			proves \eqref{eq:A}. 
			
			Fix $n\in\mathbb{N}$ and let $a=h_n/(4M_n)$.
			For $|s|\leq a$, \eqref{eq:realization-b-comparison} gives
			\[
			|F(is)|\leq\sum_{k<n}(b_k/t_k)|s|+\sum_{k\geq n}b_k
			\leq h_n/4+h_n/16=5h_n/16.
			\]
			Since $1-e^{-w}=w\int_0^1 e^{-tw} dt$ and $\operatorname{Re} F(is)\geq0$,
			we have $|1-\varphi(z(s))|\leq|F(is)|<h_n$.
			Then
			\(z([-a,a])
			\subset\{\zeta\in\mathbb{T}:\varphi(\zeta)\in S(1,h_n)\}\).
			As $a\leq1/64$,
			\[
			\rho_\varphi(h_n)\geq\frac2\pi\arctan a
			\geq\frac a\pi=\frac{h_n}{4\pi M_n}.
			\]
		\end{proof}

		It follows from \Cref{lem:realization} that
		\[
		\rho_\varphi(h_n)\psi(A\psi^{-1}(1/h_n))
		\geq c\frac{h_n}{M_n}\psi(Ax_n)=c.
		\]
		Thus $C_\varphi$ is compact on
		$H^2$ but noncompact on $H^\psi$.
		
		Fix $B,D>1$, \(\delta > 0\) and a sequence \((y_j)\) with $y_j\to\infty$
		and ${\psi(y_j/B)}/{\psi(y_j)}\to0$. Put $s_j=1/\psi(y_j)$ and
		$m_j=\min\{n:b_n<32s_j\}$ for each $j$.
		Since \(b_n > 0\) and \(s_j \to 0\),
		we have $m_j\to\infty$.
		\Cref{lem:realization} gives
		\(\rho_\varphi(s_j) \leq C {s_j}/{M_{m_j}}\)
		and 
		\(h_{m_j} \leq1024s_j\).
		If $y_j>x_{m_j}$ for infinitely many $j$, then
		\[
		\frac{\psi(y_j/B)}{\psi(y_j)}\geq\frac{\psi(x_{m_j}/B)}{1024\psi(x_{m_j})}.
		\]
		This contradicts \eqref{eq:badG} and ${\psi(y_j/B)}/{\psi(y_j)}\to0$.
		Hence there exists \(j_1\in\mathbb{N}\) such that $y_j\leq x_{m_j}$ for all $j \geq j_1$.
		By \eqref{eq:inf0} there are
		$0<\varepsilon<1$ and \(j_2 \in \mathbb{N}\)
		for which \({G_{B,D,\varepsilon}(x_n)}/{M_n} < {\delta}/{C}\)
		for every \(n \ge j_2\).
		Since ${\psi(y_j/B)}/{\psi(y_j)}\to0$, there exists \(j_3\in\mathbb{N}\) such that
		${\psi(y_j/B)}/{\psi(y_j)}\leq\varepsilon$ for all $j \geq j_3$. Consequently,
		\[
		\rho_\varphi(s_{j_0})\psi(Dy_{j_0})
		\leq C\frac{\psi(Dy_{j_0})}{M_{m_{j_0}}\psi(y_{j_0})}
		\leq C\frac{G_{B,D,\varepsilon}(x_{m_{j_0}})}{M_{m_{j_0}}}
		< \delta,
		\]
		where
		\(j_0\ge\max\{j_1,j_3\}\) so that \(m_j\ge j_2\) for every \(j\ge j_0\).
		Thus condition \eqref{eq:B} holds by \Cref{prop:bridge}.
		Hence $C_\varphi$ is strictly singular
		on $H^\psi$ by \Cref{thm:operator-classification}.
	\end{proof}

	\section{Examples and further results}\label{sec:examples-remarks}

	As we observed in \Cref{sec:introduction}, the example \cite[Theorem 4.1]{MR3096575} gives a Hardy--Orlicz space $H^\psi$
	on which the lens map with parameter $1/2$ induces a strictly singular
	but noncompact composition operator. It follows from
	\Cref{thm:growth-classification} that $\psi$ fails to satisfy
	condition \ref{cond:C}. Hence, by \Cref{prop:delta02}, $\psi$
	satisfies neither the $\Delta_2$-condition nor the $\Delta^0$-condition.
	Can condition \ref{cond:C} hold for an Orlicz
	function satisfying neither of these two growth conditions?
	The following example gives an affirmative answer.

	\begin{proposition}\label{prop:oscillating-example}
	There exists an Orlicz function \(\psi\notin\Delta_2 \cup \Delta^0\) that satisfies condition \ref{cond:C}.
	\end{proposition}
	
	\begin{proof}
	Put $T_1=0$ and $T_{n+1}=T_n+3n+1$ for each \(n\in\mathbb{N}\). Define
	\[
	 p(s)=\begin{cases}
		 2,&T_n\leq s\leq T_n+n,\\
		 2+s-T_n-n,&T_n+n\leq s\leq T_n+2n,\\
		 n+2,&T_n+2n\leq s\leq T_n+2n+1,\\
		 n+2-(s-T_n-2n-1),&T_n+2n+1\leq s\leq T_{n+1}.
		 \end{cases}
	\]
	Thus $p\geq2$ and 
	\begin{equation}\label{eq:Lipschitz}
		|p(s)-p(t)|\leq|s-t|.
	\end{equation}
	Define $\psi(x)=x^2$ for $0\leq x\leq1$ and
	\[
	 \psi(e^s)=\exp\left(\int_0^s p(u) du\right)\qquad(s\geq0).
	\]
	Then $\psi$ is an Orlicz function and $\psi(x) \geq x^2$.

	We next verify failure of the two growth conditions. For \(s\geq 0\) and $a>1$,
	\begin{equation}\label{eq:logR}
		\log \frac{\psi(ae^s)}{\psi(e^s)}=\int_s^{s+\log a}p(u) du.
	\end{equation}
	Taking $a=2$ and $s=T_n+2n$, we obtain
	${\psi(2e^{T_n+2n})}/{\psi(e^{T_n+2n})}=2^{n+2}\to\infty$,
	since $\log 2<1$ and $p=n+2$ on $[T_n+2n,T_n+2n+1]$.
	Thus $\Delta_2$ fails. For each fixed $\beta>1$ and every integer $n\geq\log\beta$,
	we have $p=2$ on $[T_n,T_n+\log\beta]$, so
	${\psi(\beta e^{T_n})}/{\psi(e^{T_n})}=\beta^2$.
	Hence $\Delta^0$ also fails.
	
	It remains to verify condition \ref{cond:C}. Fix $\alpha>1$ and suppose
	${\psi(\alpha x_n)}/{\psi(x_n)}\to\infty$, $x_n\to\infty$.
	Without loss of generality, assume that \(x_n > 1\).
	Let $s_n=\log x_n$. Then \eqref{eq:Lipschitz} and \eqref{eq:logR} yield
	\[
	 \log \frac{\psi(\alpha x_n)}{\psi(x_n)}\leq p(s_n)\log \alpha+(\log \alpha)^2/2.
	\]
	Hence $p(s_n)\to\infty$. The same estimate gives
	\[
	 \log \frac{\psi(x_n/2)}{\psi(x_n)}\leq- p(s_n)\log2+(\log2)^2/2\to-\infty.
	\]
	Hence \ref{cond:C} holds.
	\end{proof}

	For $0<\alpha<1$, the lens map $\varphi_\alpha$ is defined by
	\[
	 \varphi_\alpha(z)=
	 \frac{(1+z)^\alpha-(1-z)^\alpha}
	      {(1+z)^\alpha+(1-z)^\alpha},\quad z\in{\mathbb{D}}.
	\]
	In the proof of \cite[Theorem 4.1]{MR3096575},
	Lef\`evre et al. take $\alpha=1/2$ and choose $\psi$
	so that $\psi(2x_n)=[\psi(x_n)]^2$ for some sequence
	$x_n\to\infty$. For $\alpha=1/k$, we shall arrange that
	$\psi(2x_n)=2^{2k}[\psi(x_n)]^k$.
	By \Cref{thm:growth-classification}, the Orlicz function
	thus obtained fails to satisfy condition \ref{cond:C}.

	\begin{proposition}\label{thm:example-noncompact-SS}
	Let $k\geq2$ be an integer. Then there exists an Orlicz function $\psi$ 
	such that $C_{\varphi_{1/k}}$ is strictly singular
	and noncompact on $H^\psi$.
	\end{proposition}
	\begin{proof}
	Let $q=2k$, and put \(x_1=1\) and \(x_{n+1}= q(2x_n)^{q-1}\) for \(n\in\mathbb{N}\).
	For each \(n\in\mathbb{N}\), we set
	\[
	\ell_n(t)=q(2x_n)^{q-1}t-(q-1)(2x_n)^q,\qquad
	t\geq0.
	\]
	Let 
	\(\psi(t)=\max\{t^2,\sup_n\ell_n(t)\}\).
	Since $t\mapsto t^q$ is convex on $[0,\infty)$, we obtain
	\[
	\ell_n(t)=(2x_n)^q+q(2x_n)^{q-1}(t-2x_n)\leq t^q .
	\]
	Thus 
	\begin{equation}\label{eq:t2psi}
		t^2\leq\psi(t)\leq\max\{t^2,t^q\},
	\end{equation} 
	which
	gives
	$(2x_n)^q=\ell_n(2x_n)\leq\psi(2x_n)\leq(2x_n)^q$.
	For $j<n$, $q(2x_j)^{q-1} = x_{j+1}\leq x_n$ by definition. Thus
	\[
	\ell_j(x_n)=q(2x_j)^{q-1}x_n-(q-1)(2x_j)^q
	\leq q(2x_j)^{q-1}x_n\leq x_n^2 .
	\]
	For $j\geq n$, $x_n\leq x_j$ and $q>2$, so
	\[
	\ell_j(x_n)=(2x_j)^{q-1}[qx_n-2(q-1)x_j]
	\leq(2x_j)^{q-1}(2-q)x_j\leq0 .
	\]
	Consequently
	$\psi(x_n)=\max\{x_n^2,\sup_j\ell_j(x_n)\}=x_n^2$.
	Since $t\mapsto t^2$ and \(\ell_n\) are convex and nondecreasing, \(\psi\) is an Orlicz function.
	
	Write $\rho=\rho_{\varphi_{1/k}}$. 
	By \cite[Lemma 3.3]{MR3096575}, there exists constants
	$C>0$ so that
	\begin{equation}\label{eq:crhoC}
		ch^k \leq \rho(h)\leq Ch^k
	\end{equation}
	for $h>0$,
	which implies condition \eqref{eq:A}. For $y\geq1$ and $\varepsilon>0$,
	\eqref{eq:t2psi} implies
	$\psi(y)\leq y^q$ and $\psi(\varepsilon y)\geq\varepsilon^2y^2$,
	so
	$\psi(\varepsilon y)\geq\varepsilon^2\psi(y)^{1/k}$.
	Put $y_h=\psi^{-1}(1/\rho(h))$.
	Choose $h_1>0$ so that $y_h\geq1$ for $0<h<h_1$.
	Hence
	\[
	h\psi(\varepsilon y_h)\geq\varepsilon^2h\rho(h)^{-1/k}
	\geq\varepsilon^2C^{-1/k}>0
	\]
	for $0<h<h_1$,
	which establishes condition \eqref{eq:B}.
	Thus $C_{\varphi_{1/k}}$ is strictly
	singular on $H^\psi$.
	
	Put $h_n=x_n^{-2}$. Then $\psi^{-1}(1/h_n)=x_n$ and
	$\psi(2x_n)=(2x_n)^q$. The estimate \eqref{eq:crhoC} gives
	\[
	 \rho(h_n)\psi(2\psi^{-1}(1/h_n))
	 \geq ch_n^k(2x_n)^q=c2^q>0.
	\]
	Hence \(C_{\varphi_{1/k}}\) is noncompact on $H^\psi$ by \cite[Theorem 4.18]{MR2681410}.
	
	\end{proof}

	\begin{remark}
		In fact, strict singularity of \(C_{\varphi_{1/k}}\) can be obtained by \cite[Proposition 8.1]{ShiLi}.
		The inequalities $t^2\leq\psi(t)\leq t^2+t^q$ give
		\begin{equation}\label{eq:qpsi2}
			H^q\subset H^\psi\subset H^2,\qquad
			\|f\|_2\leq\|f\|_\psi\leq2\|f\|_q.
		\end{equation}
		Thus $C_{\varphi_{1/k}}$ on $H^\psi$ factors through the strictly
		singular map $H^2\to H^q$, that is
		\[
		H^\psi\xrightarrow{i}H^2\xrightarrow{C_{\varphi_{1/k}}}H^q
		\xrightarrow{j}H^\psi,
		\]
		where $i:H^\psi\hookrightarrow H^2$, $i(f)=f$, and
		$j:H^q\hookrightarrow H^\psi$, $j(f)=f$.
		By \cite[Proposition 8.1]{ShiLi},
		$C_{\varphi_{1/k}}:H^2\to H^q$ is strictly singular, so
		$C_{\varphi_{1/k}}$ is strictly
		singular on $H^\psi$ by \eqref{eq:qpsi2}.
		
	\end{remark}

	\medskip{\bf Data Availability}  No data was used to support this study.\medskip
	
	{\bf Conflicts of Interest}  The author declares no conflicts of interest.\medskip
	
	{\bf Use of AI tools} During the preparation of this work the author used AI to improve the wording and presentation. The author takes full responsibility for the content of the publication.
	
\end{document}